\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathrsfs,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.08in,textheight=9.03in,centering]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{20,73,116}
\usepackage[unicode,colorlinks,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
pdftitle={The twisted second moment of primitive cubic Dirichlet L-functions over the rationals},
pdfauthor={},pdfsubject={Mean values of primitive cubic Dirichlet L-functions}]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\allowdisplaybreaks[2]
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ep}{\varepsilon}

\newcommand{\one}{\mathbf 1}
\newcommand{\N}{\mathrm N}
\newcommand{\M}{\mathcal M}

\newcommand{\cL}{\mathcal L}

\newcommand{\cA}{\mathcal A}

\newcommand{\cF}{\mathcal F}

\newcommand{\fp}{\mathfrak p}
\newcommand{\wh}{\widehat}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\real}{\operatorname{Re}}
\newcommand{\imag}{\operatorname{Im}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\cub}[2]{\big(\frac{#1}{#2}\big)_3}
\newcommand{\isc}{\in\mathcal C}
\newcommand{\nsc}{\notin\mathcal C}
\newcommand{\avint}[1]{\frac{1}{2\pi\ii}\int_{(#1)}}

\newcommand{\gfac}{\mathfrak g}
\newcommand{\cubicfamily}{\sum_{\substack{q\ge 1\\(q,3)=1}}\ \sum_{\substack{\chi\ \mathrm{primitive}\bmod q\\\ord\chi=3}}}

\title[Second moment of cubic Dirichlet $L$-functions]{The twisted second moment of primitive cubic\\
 Dirichlet $L$-functions over the rationals}
\date{}

\begin{document}
\begin{abstract}
We study the central mean square of primitive Dirichlet
$L$-functions of exact order three. For a fixed twist $\chi(H)$
and conductors up to $Q$ prime to $3$, we derive a main term
$d_H Q\log Q$ with an unconditional error
$O_H(Q)$. We give a positive Euler product and its modification
for unrestricted conductors. Our estimates apply to sharp
cutoffs, growing twists and bounded vertical shifts.
For a difference of completed moments at the scale of the zeros
we determine two additional orders. We use the functional
equations of a pure cubic field and of Patterson's cubic
Gauss series. In the mean square estimate we introduce two
divisors of the conductor and a finite sum of corrections which
cancels the linear terms at large primes in two inverse $L$-functions
after reflection.
\end{abstract}
\maketitle

\section{The results}\label{sec:intro}

Let $h_1,h_2$ be positive integers, $H=h_1h_2^2$ and $R=\rad H$.
We take $\rad 1=1$. For $\Phi\in C_c^\infty(0,\infty)$, put
\begin{equation}\label{moment}
 M_H(Q;\Phi)=
 \cubicfamily
  \chi(h_1)\cl{\chi(h_2)}
  \left|L\left(\tfrac12,\chi\right)\right|^2
  \Phi\left(\frac qQ\right).
\end{equation}
Conjugate characters occur separately. Since characters vanish on
nonunits, the twist is $\chi(H)$ even when $(q,H)>1$.
We use $\wh\Phi(s)=\int_0^\infty\Phi(y)y^{s-1}\dd y$ and
$\cL=\log Q$, with $Q\ge 3$.

Let $\omega(n)$ be the number of distinct prime factors of $n$.
Put $J=1+\log R$ and let $\sum_\chi^*$ restrict the
characters to primitive characters of exact order three.
\begin{theorem}\label{thm:main}
Unconditionally and uniformly in the twist,
\begin{align}
 \sum_{\substack{q\le Q\\(q,3)=1}}\sum_{\chi}^*
      \chi(H)|L(1/2,\chi)|^2
    &=d_H Q\log Q+O\big(Q\min(\cL,J)\big),                \label{sharp}\\
 M_H(Q;\Phi)
    &=d_H\wh\Phi(1)Q\log Q+
                 O_\Phi\big(Q\min(\cL,J)\big).             \label{smooth}
\end{align}
The second formula holds also for any fixed compactly supported
function of bounded variation in $(0,\infty)$ and for
$W(y)=\exp(-\log^2 y)$. The coefficient $d_H$ is given by
\eqref{dH} and is strictly positive.
\end{theorem}
In particular, for fixed $H$ the relative error in
\eqref{sharp} is $O_H(1/\log Q)$.
When $R=Q^{o(1)}$ the error is $o(Q\log Q)$.
This error is absolute and the main coefficient can decrease
with the twist.

Here is an explicit description of the constants. Put
\begin{equation}\label{density}
 \rho=\frac{2\pi}{9\sqrt3}
 \prod_{p\equiv1\ (3)}(1+2p^{-1})(1-p^{-1})^2
 \prod_{p\equiv2\ (3)}(1-p^{-2}),\quad
 c_p=\begin{cases}(1+2/p)^{-1},&p\equiv1\pmod3,\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation}
For $j=0,1,2$ let
\[
 U_j(x)=\sum_{\substack{b,c\ge0\\j+b+2c\equiv0\ (3)}}x^{b+c}.
\]
Summing three geometric series gives
\begin{equation}\label{local}
 U_0(x)=\frac{1+x^3}{(1-x^2)(1-x^3)},\qquad
 U_1(x)=U_2(x)=\frac{x+x^2+x^3}{(1-x^3)^2}.
\end{equation}
Let $j_p$ denote the least nonnegative residue of $\ord_p H$ modulo $3$.
With $x=p^{-w}$ in each local factor, define
\begin{align}
 D_{H,p}(x)&=\begin{cases}
  1+c_p(U_0(x)-1),&p\nmid H,\\
  c_p U_{j_p}(x),&p\mid H ,
 \end{cases}\notag\\
 \cA_H(w)&=\prod_p (1-p^{-2w})D_{H,p}(p^{-w}),\qquad
 d_H=\rho\,\cA_H(1/2).\label{dH}
\end{align}
The product for $\cA_H$ converges absolutely for $\real w>1/3$.
In particular, for the untwisted moment one can use
\begin{equation}\label{d1}
 d_1=\rho\,\frac{\zeta(3/2)^2}{\zeta(3)}
 \prod_{p\equiv1\ (3)}
 \left(c_p+\frac{1-c_p}{U_0(p^{-1/2})}\right).
\end{equation}
For the twist one can evaluate a finite product. Set
$R_*=\prod_{p\mid H,\ j_p\ne0}p$. Then
\begin{equation*}
 \frac{d_H}{d_1}=
 \prod_{p\mid R}\frac{c_p}{c_p+(1-c_p)/U_0(p^{-1/2})}
 \prod_{p\mid R_*}\frac{\sqrt p}{p-\sqrt p+1}.
\end{equation*}
Indeed $U_1(x)/U_0(x)=x/(1-x+x^2)$. The first product retains
the conductor condition even when $H$ is a cube. In particular
\[
 \frac{1}{\sqrt{R_*}\log(2+\log R)}\ll d_H\le d_1.
\]
To see the lower bound, each factor of the first product is at
least $c_p$. For $p\le 2+\log R$ use
$\sum_{p\le y,\ p\equiv1\ (3)}1/p\le \tfrac12\log\log y+O(1)$
and for the larger prime factors use $\omega(R)\ll1+\log R$.
The last product is at least $R_*^{-1/2}$. Thus, for instance,
\eqref{sharp} is a relative asymptotic uniformly for
$R\le(\log Q)^{2-\delta}$ for every fixed $0<\delta<2$.

\begin{corollary}\label{cor:all}
If the condition $(q,3)=1$ is dropped from \eqref{moment} and
\eqref{sharp}, the same conclusions hold with
\begin{equation}\label{all}
 d_H^{\rm all}=d_H\left(1+
 \frac{2\one_{3\nmid H}}{9U_0(3^{-1/2})}\right).
\end{equation}
\end{corollary}
We denote either coefficient by $d_H^*$, restricting the
conductor sum as appropriate. Numerically,
$d_1\simeq1.352276156$ and $d_1^{\rm all}\simeq1.487948328$.
Throughout the paper $\mathcal C$ is the set of positive
integer cubes. Reducing positive exponents in $H$ modulo three
to the set $\{1,2,3\}$ leaves both the twist and all our
Euler factors unchanged. We may therefore suppose $H\le R^3$.

\subsection{A displacement of the central point}

For two complex variables define
\[
 U_j(x,y)=\sum_{\substack{b,c\ge0\\j+b+2c\equiv0\ (3)}}x^b y^c,
 \qquad U_j(x,x)=U_j(x).
\]
Define $D_{H,p}(x,y)$ by the rule in \eqref{dH} with these
two-variable functions, and write
\[
 \cA_H(w_1,w_2)=\prod_p (1-p^{-w_1-w_2})
                       D_{H,p}(p^{-w_1},p^{-w_2}).
\]
We use $\cA_H^*$ for this function in the family prime to three,
and in the unrestricted family for its product with
\[
   1+\frac{2\one_{3\nmid H}}{9 U_0(3^{-w_1},3^{-w_2})}.
\]
Thus $\cA_H(w,w)=\cA_H(w)$. For $\real w_i\ge 1/3+\delta$
these products converge absolutely with a uniform upper bound for
every $\delta>0$. Indeed outside $H$ the degree-two term $xy$
is canceled except for a coefficient $O(1/p)$. For $p\mid H$
with $j_p=0$ we have
\[
 U_0(x,y)=\frac{1-(xy)^3}{(1-xy)(1-x^3)(1-y^3)}
\]
and $c_p\le1$. At the remaining primes the factors are
$O_\delta(p^{-1/3-\delta})$. The same bounds on a slightly larger
region give uniform bounds on derivatives within this region.
The diagonal Dirichlet series before removal of
$\zeta(w_1+w_2)$ in the first family is
\begin{equation}\label{twodiag}
 \sum_{Hmn^2\isc}\frac{c(Hmn)}{m^{w_1}n^{w_2}}
       =\zeta(w_1+w_2)\cA_H(w_1,w_2),
       \quad c(l)=\prod_{p\mid l}c_p .
\end{equation}
At first both exponents are taken in absolute convergence.

For every character considered here the parity is even. Put
\[
 C(z)=\pi^{-z/2}\frac{\Gamma(1/4+z/2)}{\Gamma(1/4)},\qquad
 \mathscr L_\chi(z)=q^{z/2}C(z)L(1/2+z,\chi).
\]
Fix $T_0>0$ and $t\in[-T_0,T_0]$. For either family put
\begin{align}
 \M_{H,t}(u)
   &=\sum_\chi^*\Phi(q/Q)\chi(H)
          \mathscr L_\chi(u+\ii t)\mathscr L_{\bar\chi}(u-\ii t),
                      \label{shmoment}\\
 F_{H,t}(u)
   &=2\rho u\,\zeta(1+2u)\wh\Phi(1+u)
          C(u+\ii t)C(u-\ii t)\notag\\
   &\hspace{16mm}\times
           \cA_H^*(1/2+u+\ii t,1/2+u-\ii t).\label{shcoeff}
\end{align}
The functional equation
$\mathscr L_\chi(z)=\epsilon_\chi\mathscr L_{\bar\chi}(-z)$,
$\epsilon_\chi=\tau(\chi)/\sqrt q$, makes $\M_{H,t}$ even in $u$.
Here $\tau(\chi)$ is the usual Gauss sum with positive exponent.
We include $\Phi=\one_{(0,1]}$, with $\wh\Phi(s)=1/s$,
in the following result.
\begin{theorem}\label{thm:shift}
Put $L_*=\min(\cL,J)$. For fixed $C_0>0$ and nonnegative
integers $j,k$, uniformly in $H$, $|t|\le T_0$,
$|\imag u|\le C_0$ and $\sigma=|\real u|\le 1/40$, we have
\begin{align}
  \M_{H,t}(u)
   &= Q\,\frac{Q^u F_{H,t}(u)-Q^{-u}F_{H,t}(-u)}{2u}
                   +\mathcal E_{H,t}(u),                 \label{shiftedfull}\\
  |\partial_u^j\partial_t^k\mathcal E_{H,t}(u)|
   &\ll Q\big(L_*^{j+k+1}e^{C\sigma L_*}
                         +Q^\sigma e^{-c\sqrt{\cL}}\big). \label{der24}
\end{align}
The quotient is interpreted by continuity. The weights can
be chosen as in Theorem~\ref{thm:main} or as just specified.
Here $C,c>0$ are absolute. The implied constant may
depend on $j,k,C_0,T_0,\Phi$. For $\Phi=W$ and sufficiently
small fixed upper limit on $\sigma$ the second summand
in the error bound may be omitted.
\end{theorem}

At $u=0$ this gives both estimates of Theorem~\ref{thm:main}
on replacing $L(1/2,\chi)$ by $L(1/2+\ii t,\chi)$ and
using the coefficient
\begin{equation}\label{vert}
                 d_H^*(t)=\rho\,\cA_H^*(1/2+\ii t,1/2-\ii t).
\end{equation}
It can be complex when there is a twist. Without one it
is positive, by the local formula for $U_0(x,\bar x)$.
For fixed $H$ the error and every indicated derivative
are $O(Q)$ throughout the strip $|\real u|\le c/\sqrt{\cL}$.
Put $F=F_{H,t}$, $u=x/\cL$, $|x|\le C_0$.
Evenness and the second derivative estimate give
\begin{align}
 \frac{\M_{H,t}(u)-\M_{H,t}(0)}{Q}
 ={}& F(0)\cL\left(\frac{\sinh x}{x}-1\right)
         +F'(0)(\cosh x-1)\notag\\
    &+\frac{F''(0)}{2\cL}x\sinh x
       +O_{H,C_0,T_0,\Phi}(|x|^2/\cL^2).                \label{micro}
\end{align}
This identifies the coefficient of $Q$ in a difference.
The error in a single central moment allows a term of order
$Q$ beyond the contribution of the cubes. See
Section~\ref{sec:variance} for an exact way to isolate it.

\subsection{Two consequences of the shift}
For fixed $H$, $|t|\le T_0$ and $m\ge1$ an integer,
\begin{align}
 &\sum_{\chi}^*\Phi(q/Q)\chi(H)
                   |\mathscr L_\chi^{(m)}(\ii t)|^2\notag\\
 &\quad=\frac{Q}{4^m}\sum_{\ell=0}^m
    \binom{m}{\ell}\frac{\partial_t^{2m-2\ell}}{2\ell+1}
     \left.\partial_u^{2\ell+1}\big(Q^u F_{H,t}(u)\big)
      \right|_{u=0}+O_{m,H,T_0,\Phi}(Q).                \label{complete25}
\end{align}
Indeed, in variables $z_1=u+\ii t,z_2=u-\ii t$,
$\partial_{z_1}\partial_{z_2}
=(\partial_u^2+\partial_t^2)/4$. Apply this operator $m$
times to \eqref{shiftedfull} and set $u=0$.
For example at $m=1$ the coefficients of $\cL^3,\cL^2,\cL$
after division by $Q$ are
\[
    F(0)/12,\qquad F'(0)/4,\qquad
                    (F''(0)+\partial_t^2 F(0))/4.
\]

For a sharp sum of the ordinary $L$-values let
$A(v)=\rho\,\zeta(1+2v)\cA_H^*(1/2+v+\ii t,1/2+v-\ii t)$.
Uniformly for $0\le v\le 1/40$ and fixed $H$,
\begin{align}
 &\sum_{q\le Q}\sum_\chi^*\chi(H)|L(1/2+v+\ii t,\chi)|^2
       =Q A(v) \notag\\
 &\qquad{}+ \frac{Q^{1-2v}}{1-2v}
           \frac{|C(-v+\ii t)|^2}{|C(v+\ii t)|^2} A(-v)
       +O_{H,T_0}\big(Q^{1-v}+Qe^{-c\sqrt{\cL}}\big).    \label{ordinary25}
\end{align}
The main terms are combined by continuity at zero.
On $X/2<q\le X$ take the test $y^{-v}\one_{(1/2,1]}(y)$
in \eqref{shiftedfull} and divide by $X^v |C(v+\ii t)|^2$.
Its variation is bounded uniformly, and the proof below
gives uniform constants for these tests. Summing over dyadic
$X$ gives \eqref{ordinary25}, with the same convention at
bounded scales as in Section~\ref{sec:reduction}.
When the family prime to three is chosen, all such sums
are restricted to $(q,3)=1$.

\subsection{Method}
The cubic family in \eqref{moment} is the rational family studied in the
first moment by Baier and Young~\cite{BY}, Gao and Zhao~\cite{GZ1}
and Hong~\cite{Hong}. In particular, the conductor sum in
Section~3.2 of~\cite{Hong} will occur with argument $Hmn^2$.
The second moment in~\cite[Theorem~1.2]{Hong} and
\cite[Theorem~1.3]{dF} averages Hecke $L$-functions over ideals.
In \eqref{moment} the summation indices of the $L$-series
are rational integers. Also the parameter ideal away from
three must have squarefree \emph{norm}. For instance the
product of two conjugate prime ideals above a split prime
is squarefree as an ideal but its norm is a square.

The terms with $Hmn^2$ a cube give a pole of $\zeta(2w)$ at $w=1/2$.
For the other terms we follow the idea of coefficient reflection in
Z.~Hong's function field manuscript \emph{Twisted second moment of
primitive cubic $L$-functions}. We compare two expressions for
the same block after expanding its local correction factors. Over a finite
field the reflected lengths can be indexed by polynomial
degrees. Here we use real logarithmic lengths and a
Mellin variable for the conductor.
The analogue of the polynomial functional equation is that of
$\zeta_{\Q(\sqrt[3]{Hmn^2})}(s)/\zeta(s)$, with root number one.
One must project onto principal characters \emph{after} including
the character attached to each correction factor.

Our use of this reflection is in a positive mean square
over all ideals. To follow the lengths of two integers
through the change of conductor we keep two divisors of
the primitive conductor. The ordinary Dirichlet functional
equation interchanges them. In the reflected expression a
joint coefficient of three inverse Euler products occurs.
We add a finite correction on the original side. It costs
little by Cauchy--Schwarz, and it makes the two linear
terms at every sufficiently large prime disappear on the
reflected side. For the remaining inverse zeta factor one
has to control primes dividing the conductor. We insert
five of these primes at a time into the second divisor
and apply reflection on the larger scale.

The single-variable approximate functional equation produces
an ordinary correlation and a correlation containing the
root number. For the latter we use the functional equation
behind the Gauss series in \cite[Lemma~2.1]{Hong}, keeping
the unrestricted moduli until the last step. The same
two divisors give control of squarefull moduli. We impose
squarefree rational norm by a divisor sum whose length depends
on the distance from $\sqrt q$.

Section~\ref{sec:reduction} reduces the moment to two
estimates for polynomials at logarithmically localized
lengths. Sections~\ref{sec:packets}--\ref{sec:correct23}
establish the mean square needed in both. We prove the
Gauss sum estimate in Section~\ref{sec:raw22}, impose the
norm condition in Sections~\ref{sec:sieve}--\ref{sec:extra}
and handle the endpoints in Section~\ref{sec:sharp}.
All primes $p$ are rational unless indicated otherwise.
A superscript $(3)$ omits primes over three. Vertical
integrals on $(b)$ run upwards on $\real s=b$.

\section{Reduction to two localized correlations}\label{sec:reduction}

\subsection{Weights and a pointwise estimate in the two lengths}
For any character $\chi$ on the integers, primitive or not,
write
\[
       P_M(\chi;h)=\sum_{n\ge1}\frac{\chi(n)}{\sqrt n}h(n/M).
\]
Use weights $h$ given by Mellin inversion, with transforms
holomorphic for $\real w>-5/2$ and satisfying
\begin{equation}\label{hclass}
      \wh h(1/2)=0,\qquad
      |\wh h(w)|\ll \exp(-9(\imag w)^2/10)
\end{equation}
on each fixed closed vertical strip inside this half-plane,
with the constant in the second bound allowed to depend on
the strip. We use bounded families of such weights, including
complex ones. At zero they are $O(x^2)$, and they decrease
rapidly at infinity. The same bounds in $x$ hold for their
logarithmic derivatives.

Write $h_D(n;q)=h(n e^D/\sqrt q)$ and
$P_D^\circ(\chi;h)=P_{\sqrt q e^{-D}}(\chi;h)$, where $q$
is the conductor. For a conductor test $\phi$ and two weights
$h,k$ define
\begin{align}
 \mathcal A_H(D,D';\phi)
   &=\sum_\chi^* \phi(q/Q)\chi(H)
                P_D^\circ(\chi;h)P_{D'}^\circ(\bar\chi;k),
                                                       \label{Ak24}\\
 \mathcal B_H(D,D';\phi)
   &=\sum_\chi^* \phi(q/Q)\chi(H)\epsilon_\chi
                P_D^\circ(\bar\chi;h)P_{D'}^\circ(\bar\chi;k).
                                                       \label{Bk24}
\end{align}
A sum with no displayed range for $q$ includes all conductors
in the chosen family. With $c(n)$ of \eqref{twodiag}, let
$c^*(n)=c(n)$ in the family prime to three and
$c^*(n)=c(n)(1+2\one_{3\nmid n}/9)$ otherwise. Put
\begin{align}
 \mathcal C_H(D,D';\phi)
   =\rho Q\int_0^\infty\phi(y)
       \sum_{Hmn^2\isc}\frac{c^*(Hmn^2)}{\sqrt{mn}}\,
          h_D(m;Qy)k_{D'}(n;Qy)\dd y .                   \label{Cdd22}
\end{align}
We suppress $h,k$ from the notation. We always use the
same weights in $\mathcal A_H$ and $\mathcal C_H$.
Let $W(y)=e^{-\log^2 y}$ and $\varpi_\tau(y)=W(y)y^{\ii\tau}$.

\begin{proposition}\label{prop:kernel}
Let $0\le D,D'\le\cL$ and set $U=1+D+D'$.
There are absolute constants $C,c>0$ such that
\begin{align}
 |\mathcal A_H-\mathcal C_H|+|\mathcal B_H|
     &\ll Q R^C\exp\big(C\log^2(2+|\tau|)-cU\big)
                  \qquad(\phi=\varpi_\tau).             \label{E23}
\end{align}
For $\phi$ the indicator of any subinterval of $[1/2,2]$,
with either endpoint convention, there are absolute
constants $C_1,c>0$ such that
\begin{align}
 |\mathcal A_H-\mathcal C_H|+|\mathcal B_H|
     &\ll Q e^{-c\sqrt U}\qquad (U\ge C_1 J).                  \label{kernelsharp24}
\end{align}
This last estimate holds also for $\phi=W$.
All estimates are uniform over bounded families in
\eqref{hclass}.
\end{proposition}

We record the elementary absolute bound
\begin{equation}\label{cube24}
 |\mathcal C_H(D,D';\phi)|\ll Q e^{-c|D-D'|}
                                           \int_0^\infty|\phi(y)|\dd y.
\end{equation}
In fact for any $0<\delta<1/6$ we have
\begin{equation}\label{logab}
 \sum_{\substack{(a_1,a_2)=1\\Ha_1 a_2^2\isc}}
                  (a_1a_2)^{-1/2+\delta}\ll_\delta1
          \qquad(0<\delta<1/6),
\end{equation}
by Euler multiplication. Away from $H$ nonzero exponents
are multiples of three, and at $p\mid H$ with nonzero
exponent modulo three the factor is $O(p^{-1/2+\delta})$.
For $m=g a_1,n=g a_2$ with $(a_1,a_2)=1$, the two weights
decay exponentially away from their centers in $\log g$.
Every unit interval in $\log g$ has bounded harmonic mass.
Thus the sum over $g$ with weight $1/g$ costs at most
$C e^{-c|D-D'|}(a_1a_2)^c$. This proves \eqref{cube24}
by \eqref{logab}.

\subsection{From the proposition to the moments}
We prove Theorem~\ref{thm:shift} first for $W$ and the
intervals of Proposition~\ref{prop:kernel}. All estimates
will be uniform in the two endpoints. For
$|\real z|\le 1/16$, $|\imag z|\le T_0+C_0+1$, set
\begin{align}
 G_z(v)&=\left(1-\frac{v^2}{(1/2-z)^2}\right)
          \left(1-\frac{v^2}{(1/2+z)^2}\right),\notag\\
 \wh h_z(w)&=e^{(w-z)^2}G_z(w-z)C(w),\qquad
 \wh f_z(v)=\frac{\wh h_z(z+v)}{v C(z)}
                                      \quad(\real v>0). \label{fshift}
\end{align}
At $z=0$ one may also use the single factor $G_0(v)=1-4v^2$
when no differentiation in $z$ is needed. The zero at $-1/2$
of $G_z(w-z)$ removes the first pole of $C(w)$ there,
and its zero at $1/2$ gives \eqref{hclass}.
Thus $h_z$, as well as any fixed number of its derivatives
in $z$ for the two-factor choice, satisfies \eqref{hclass}
uniformly. Moving the Mellin line gives $f_z(x)=1+O(x^{1/4})$
near zero and rapid decay at infinity.

The approximate functional equation at equal lengths is
\begin{align}
 \mathscr L_\chi(z)
     &=U_\chi(z)+\epsilon_\chi U_{\bar\chi}(-z),          \label{single}\\
 U_\chi(z)
     &=q^{z/2} C(z)\sum_{n\ge1}\frac{\chi(n)}{n^{1/2+z}}
                         f_z(n/\sqrt q)
       =\int_0^\infty e^{zD} P_D^\circ(\chi;h_z)\dd D .   \label{u24}
\end{align}
For \eqref{single} integrate
$\mathscr L_\chi(z+v)e^{v^2}G_z(v)/v$ on the line two
and move it to $-2$, using the functional equation and
$G_{-z}(-v)=G_z(v)$. The last equality follows from Mellin
inversion on $\real w=2$ followed by integration of
$e^{(z-w)D}$. Under the conductor tests considered here
we can truncate each integral at $\cL$ at a total cost
$O_B(Q^{-B})$ for any fixed $B$, including a fixed number
of derivatives. For $q\le Q^{3/2}$ this follows from
$\sqrt q e^{-\cL}\le Q^{-1/4}$ and rapid decrease, and
for larger $q$ the test is either zero or Gaussian in the
logarithm, absorbing all polynomial costs.

Put $z_1=u+\ii t$, $z_2=u-\ii t$. On multiplying
\eqref{single} for $\chi,z_1$ and $\bar\chi,z_2$
we get two ordinary correlations of type \eqref{Ak24},
with arguments $(z_1,z_2)$ and $(-z_2,-z_1)$ in
\eqref{u24}, and two of type \eqref{Bk24}. For the term
with root number $\bar\epsilon_\chi$ replace $\chi$ by
$\bar\chi$ and $H$ by $H^2$, which preserves the radical.
We claim that we may discard the two root number terms
and replace the two ordinary ones by \eqref{Cdd22},
with total cost after differentiation as in \eqref{der24}.

On the complement of the square
\[
      0\le D,D'\le V_0,\qquad V_0=\min(C_1 J,\cL)
\]
use \eqref{kernelsharp24}. For $W$ one can use
\eqref{E23}, increasing $C_1$ if necessary. We have
an additional saving when the length is below one
at scale $Q$. With $U=1+D+D'$ the resulting bound on
the errors of the proposition, after modifying $c$, is
\begin{equation}\label{below25}
        \ll Q e^{-c\sqrt U-(D+D'-\cL)_+}
\end{equation}
on this complement, where $w_+=\max(w,0)$. For $W$
one can replace $\sqrt U$ by $U$. Indeed, if $D\ge\cL/2$
then for every fixed $B\ge1$ the polynomial is
$O_B((q/Q)^{B/2}e^{-B(D-\cL/2)})$ by absolute summation.
The sum of $W(q/Q)(q/Q)^B$ over the family is $O_B(Q)$
by the count of ideals in Section~\ref{sec:packets}, or
directly by lattice counting. The other polynomial costs
$O(\sqrt Q)$ in norm with weight $W$ by \eqref{E23}
at zero frequency and $H=1$, and \eqref{cube24}.
For the cubes use
$|h_D(m;Qy)|\ll_B y^{B/2}e^{-B(D-\cL/2)}m^{-B}$,
sum over the common divisor and apply \eqref{logab}.
Taking the larger of $D,D'$, using $B=4$, and taking
a geometric mean with the original bound proves \eqref{below25}.

Each differentiation in $u,t$ can introduce one factor
$D,D'$ or a derivative of a weight. Multiply \eqref{below25}
by $O(U^{j+k}e^{\sigma(D+D')})$ and integrate.
For $0\le w\le\cL$ the maximum of
$\sigma w-c\sqrt w/2$ occurs at one of the endpoints
by convexity. The extra exponential in \eqref{below25}
covers $w=D+D'>\cL$. The result is
$O(Q(1+Q^\sigma e^{-c'\sqrt{\cL}}))$. For $W$ it is
$O(Q)$ for $\sigma$ sufficiently small.

To treat the square itself note
that for $0\le V_0\le\cL$ and $|\alpha(D)|\le1$,
\begin{equation}\label{short24}
 \sum_\chi^* W(q/Q)
     \left|\int_0^{V_0}\alpha(D)P_D^\circ(\chi;h)\dd D\right|^2
                          \ll Q V_0 .
\end{equation}
Indeed expand and use \eqref{E23} at $H=1$, $\tau=0$,
with weights $h,\bar h$, and integrate \eqref{cube24}.
Since $|\phi|\ll W$, Cauchy--Schwarz with \eqref{short24}
bounds each integrated correlation on the square by
$O(Q V_0^{j+k+1}e^{2\sigma V_0})$ after differentiation, including the terms
with a root number of absolute value one. The cube integrals
there obey the same estimate by \eqref{cube24}. This proves
the claim.

\subsection{Evaluation of the two remaining cube integrals}
Restore the omitted tails of \eqref{u24} inside the cube
integrals with negligible cost as before. Write $q=Qy$
inside these integrals. In the first copy the weight
on $m,n$ apart from $1/\sqrt{mn}$ and $c^*$ is
\[
  q^u m^{-z_1} n^{-z_2} C(z_1)C(z_2)
                               f_{z_1}(m/\sqrt q) f_{z_2}(n/\sqrt q).
\]
In this display we can replace the product of the two
$f$'s by
\begin{equation}\label{prod24}
 V_{z_1,z_2}(a)=\avint{2} e^{v^2}
   \frac{C(z_1+v)C(z_2+v)}{C(z_1)C(z_2)}
           a^{-v}\frac{\dd v}{v},\qquad a=mn/q ,
\end{equation}
at cost $O(Q)$ in each fixed derivative. To see this,
first take $|\real u|\le1/32$, $|\imag u|\le C_0+1$
and real $t$ with $|t|\le T_0+1$. Put
$g_*=\sqrt{q/(a_1a_2)}$, $\ell=\log(g/g_*)$
in the notation of \eqref{logab}. The modulus of the
normalized power $q^u m^{-z_1}n^{-z_2}$ is at most
$e^{|\ell|/16}$. The two individual transition positions
and that of \eqref{prod24} lie in
$[-L_{12},L_{12}]$, $L_{12}=1+\frac12\log(a_1a_2)$.
In this interval bound the difference by a constant,
and outside it by $O(e^{-(|\ell|-L_{12})/4})$ from the
bounds at zero and infinity. The weighted harmonic sum
costs $O((1+L_{12})e^{L_{12}/16})$. Sum by \eqref{logab}.
The same estimate holds for the other copy. To use Cauchy's
formula in both variables allow also $|\imag t|\le 1/64$
with bounded real part. The only additional cost in the
harmonic sum is at most $(a_1a_2)^{1/64}$, absorbed by
\eqref{logab}. This gives the derivative bounds.

After the change, Mellin inversion and \eqref{twodiag}
give for one sign
\begin{align*}
 \rho Q\avint{2}&\frac{e^{v^2}}v Q^{u+v}
    C(z_1+v)C(z_2+v)\wh\Phi(1+u+v)\zeta(1+2u+2v)\\
 &\hspace{15mm}{}\times
 \cA_H^*(1/2+z_1+v,1/2+z_2+v)\dd v .
\end{align*}
For the additional family at three, \eqref{Cdd22}
removes the entire local sum at $3$ in this copy,
giving the factor in $\cA_H^*$ after adding both families.
The other sign replaces $u$ by $-u$ keeping $t$ fixed.
Move both lines to $\real v=-1/12$. The new integrals are
$O(Q^{1-1/24})$ on the slightly larger region just used,
hence also in any fixed derivative on the smaller region, allowing $|\imag t|\le 1/64$ as above.
The poles at $v=0$ give the two terms of \eqref{shiftedfull}.
For $u\ne0$ the residue at $v=-u$ in the first copy is
\[
 -\frac{\rho Q e^{u^2}}{2u}\,
  C(\ii t)C(-\ii t)\wh\Phi(1)
              \cA_H^*(1/2+\ii t,1/2-\ii t).
\]
It cancels the corresponding residue of the other copy.
Use continuity for $u=0$. This proves the two theorems
on the indicated intervals and for $W$, subject only to
Proposition~\ref{prop:kernel}.

For the full sharp sum add the intervals $(X/2,X]$ with
$X=Q2^{-n}$. Errors and their derivatives sum to
\eqref{der24}, with bounded initial conductors handled
directly. In the second part of the bound use $\log X\ge
\cL/2$ for $X\ge\sqrt Q$, and sum trivially below this
cutoff, decreasing $c$ if needed. For the
main terms use
$\sum_{n\ge0}2^{-n(1+u)}\int_{1/2}^1 y^u\dd y=1/(1+u)$,
and similarly for $-u$. The extension of these main terms
through the bounded and smaller scales costs $O(1)$,
including fixed derivatives, as can also be seen by Cauchy's
estimate on a fixed small circle for the omitted tail.
The same argument gives partial sharp sums for endpoints
in any fixed compact interval of positive multiples of $Q$.
Integration of interval indicators against a finite variation
measure now suffices for all the stated tests. Arbitrary
point values at jumps are allowed by the one-sided limits
of the interval estimates. The sum of the sizes of the
point corrections is bounded by the variation. The resulting
constants are uniform for bounded sup norm and variation
on a common compact interval in $(0,\infty)$.

\section{Two divisors in the mean square}\label{sec:packets}
\subsection{Parameters}
Put $K=\Q(\sqrt{-3})$, $\omega=(-1+\sqrt{-3})/2$ and
$\mathcal O=\Z[\omega]$. For an integral ideal $E$ of $\mathcal O$
prime to $3$ and $n\in\mathcal O$ put
\[
 \psi_E(n)=\cub{n}{E}.
\]
At a prime ideal $\fp\nmid3$ the symbol on units is the complex
cube root of unity corresponding to $n^{(\N\fp-1)/3}\bmod\fp$.
It is zero on nonunits and is extended multiplicatively in $E$.
We usually restrict the numerator to the rational integers.
For each rational prime $p\equiv1\pmod3$, the two choices of a prime
above $p$ give the two nontrivial local characters of order three.
There is no such character at $p\equiv2\pmod3$, and a character of
order three at $p\ne3$ is trivial on the principal units. Consequently,
the parameters for primitive cubic characters of conductor prime to $3$
are the squarefree ideals $E$ coprime to $3$ with no rational prime
divisor, excluding $E=(1)$. Their conductors are $\N E$.
See also~\cite[Lemma~2.2]{GZ}.
In other words these ideals have squarefree rational norm.
Write $\mathcal T$ for all ideals of squarefree rational
norm prime to three, including $(1)$. The two primitive
cubic characters modulo nine give all the nontrivial local
possibilities at three, by the structure of
$(\Z/3^j\Z)^\times$. Write $\xi$ for one of these two
characters or for the character identically one, with
$c_\xi=9$ or $1$ respectively. The actual conductor
of $\xi\psi_E$ for $E\in\mathcal T$ is $c_\xi\N E$.
Only the character with $c_\xi\N E=1$ is excluded in the
full primitive family.

For real $x,t$ use the functions
\begin{equation}\label{polyg}
 P_\chi(x,t)=\sum_{n\ge1}\frac{\chi(n)}{\sqrt n}
      e^{-(\log n-x)^2-\ii t(\log n-x)}.
\end{equation}
For a primitive nonprincipal $\chi$ we have
\begin{equation}\label{polymellin}
 P_\chi(x,t)=\frac1{2\sqrt\pi}\int_\R L(1/2+\ii u,\chi)
                       e^{-(u-t)^2/4+\ii ux}\dd u .
\end{equation}
This follows by a shift of contour for the Gaussian transform,
since $\chi$ is nonprincipal. In particular convexity
gives a polynomial bound in $q(2+|t|)$ independent of $x$.
We also have the elementary bounds $O(1+e^{x/2})$ for all
$x$, and $O(e^{-x^2/2})$ for $x\le-1$, even with imprimitive
characters, by absolute summation.

\subsection{The family and the norm}
Let $\mathcal A$ be the set of nonunit ideals $F_*$ supported over
split primes, with at most one prime ideal above each rational prime,
of exponent either one or two. Put
$q_0=\rad(\N F_*)$ and $\ell_*=\N F_*/q_0$. Then $\ell_*\mid q_0$,
and $\psi_{F_*}$ is primitive of conductor $q_0$.
For fixed primitive character of conductor $q_0$ there is exactly
one such label for each choice of $\ell_*\mid q_0$. Indeed at each
$p\mid\ell_*$ use the square of the conjugate prime in place of the
prime of the corresponding primitive parameter.
Let $\chi_0$ vary over primitive cubic characters of conductor $q_0>1$
prime to three. Let $\chi=\xi\chi_0$ with $\xi$ as in
Section~\ref{sec:packets}. Use both divisors
\[
            a\mid q_0,\qquad b\mid q_0,\qquad Z\le q_0 a b<2Z
\]
as labels, with no restriction on $(a,b)$. Write $\sum_{\mathcal B_Z}$
for the sum over all these data, including $\xi$. For $P_\chi$
of \eqref{polyg} put
\[
 \mathscr S(Z,x,t)=\sum_{\mathcal B_Z}
                  |P_\chi(x-\log a,t)|^2 .
\]
In this mean square $\xi$ always runs through all three
possibilities, including when we apply it to the family
with $(q,3)=1$.
We begin with the following parametrization. For a given $b,\chi_0$
the ideal $F_*$ of Section~\ref{sec:packets} with $\ell_*=b$
has norm $q_0b$. Let $I$ consist of the unique prime of $F_*$
above each $p\mid a$, to exponent one, and put $E=F_*/I$.
Then
\begin{equation}\label{twoparam}
 \N I=a,\qquad a^2\N E=q_0ab,\qquad \psi_{I E}=\chi_0 .
\end{equation}
Here $I\in\mathcal T$, the set of ideals of squarefree rational
norm prime to three. The pair $I,E$ recovers $F_*$ and both
divisors. If $p\mid(a,b)$, then $I$ and $E$ contain the same prime
above $p$. This case is needed in the reflection below.

\subsection{A second sum and the required bounds}
Retain the Gaussian \eqref{polyg} in both integer variables.
For real $x_1,x_2,t_1,t_2$ and $\chi$ in the label family put
\begin{align}
 \mathcal P_\chi(x_1,x_2;t_1,t_2)={}&
 \sum_{\substack{l_1,l_2,c\ge1\\(c,q)=1}}
 \frac{\mu(l_1)\bar\chi(l_1)\mu(l_2)\chi(l_2)\mu(c)}{l_1l_2c}
 \notag\\[-2pt]
 &{}\quad\times P_\chi(x_1-\log(l_1^2c),t_1)
       P_{\bar\chi}(x_2-\log(l_2^2c),t_2).
 \label{pairpacket}
\end{align}
The sums converge absolutely at fixed parameters. In this
formula $q$ is the conductor of $\chi$. We will prove the
following estimates.
\begin{theorem}\label{thm:ht23}
Uniformly in $Z\ge1$
and all real arguments,
\begin{align}
       \mathscr S(Z,x,t)&\ll
               Z\exp(C\log^2(2+|t|)),          \label{height23}\\
 \sum_{\mathcal B_Z}
    |\mathcal P_\chi(x_1-\log a,x_2-\log a;t_1,t_2)|
    &\ll Z\exp(C\log^2(2+|t_1|+|t_2|))
                        (1+|r_1|+|r_2|)^{48},            \label{pair23}
\end{align}
where $r_i=x_i-\tfrac12\log(Z(1+|t_i|))$.
\end{theorem}
The power $48$ is chosen for convenience. This theorem
has no loss depending on the length at bounded heights.
The proof will occupy this section and the next three.

\subsection{A preliminary reduction at large lengths}
For the rest of the proof of Theorem~\ref{thm:ht23} let
\[
 T=A+|t|,\qquad T'=1+|t|,\qquad
 r=x-\tfrac12\log(ZT'),\qquad \kappa=1/1000
\]
with $A\ge 2$. We record two facts that allow restriction
to $r\le R_0$ for a sufficiently large fixed $R_0$.
First, the analytic function of $w$ given by
\begin{equation}\label{ent24}
 e^{-t^2/4-\ii t w}
   \sum_{n\ge1}\frac{\chi(n)}{\sqrt n}
            e^{-(\log n-x+\ii t/2-w)^2}
\end{equation}
has modulus
$e^{(\imag w)^2}|P_\chi(x+\real w,t-2\imag w)|$.
On the real axis it equals $e^{-\ii t w}P_\chi(x+w,t)$.
The mean value inequality or Cauchy's integral formula
therefore bounds the squares of any fixed number of
derivatives at zero by an integral of $|P_\chi|^2$
on a fixed neighborhood in $x,t$. The same holds for
the supremum on each fixed bounded real interval on
increasing this neighborhood. This argument applies also
to nonnegative sums of squares over imprimitive parameters.

Second, the Dirichlet functional equation maps a long
polynomial to an average of short ones.
Apply it to \eqref{polymellin} and replace
$u$ by $-u$. Up to a factor of modulus one this gives the same
integral for $\bar\chi$ at $\log(q/\pi)-x,-t$, with the additional
multiplier
$\gamma(u)=\Gamma(1/4+\ii u/2)/\Gamma(1/4-\ii u/2)$.
Take $u_0=-t$. The function
\[
              \frac{\gamma(u_0+w)(T')^{-\ii w}}{(1+w^2)^2}
\]
has Fourier transform bounded by $C e^{-|y|/4}$ with a uniform
constant. Shift by $\pm\ii/4$. Stirling's formula bounds the
numerator by $C(1+|\real w|)^{1/4}$ on these two lines, since
the ratio of $1+|u_0+\real w|$ and $T'$, in either order, is
$O(1+|\real w|)$. There are no poles in between. Define
\[
 Q_\chi(z,t)=\big(1-(\partial_z-\ii t)^2\big)^2P_\chi(z,t).
\]
By Fourier inversion and Cauchy--Schwarz it follows that
\begin{equation}\label{longgauss}
 |P_\chi(x,t)|^2\ll
 \int_{\R}e^{-|y|/4}
   |Q_{\bar\chi}(\log(qT'/\pi)-x+y,-t)|^2\dd y .
\end{equation}

We explain the resulting comparison of suprema. For fixed $Z$
take a positive even function $g(t)$ whose values at arguments
within distance four have bounded ratio. Use either
$G=1$ or $G(r,t)=T^{-80}+e^{-\kappa|r|}$. Let $K_Z$ denote
the supremum of $\mathscr S(Z,x,t)/(g(t)G(r,t))$ over all
real $x,t$, assumed finite, and $K_Z^0$ the corresponding
supremum on $r\le R_0$. Then
\begin{equation}\label{twolong}
                         K_Z\ll K_Z^0 .
\end{equation}
Indeed apply \eqref{longgauss} with the center $x-\log a$.
The new center is
\[
 \log(qT'/\pi)-x+\log a+y
              =\log(ZT')-x-\log b+y+O(1)
\]
by the defining inequalities on the labels. Absorb the bounded
change by translation in the integral for each character.
Interchange $a,b$ and conjugate. The displacement for the
new label is $-r+y$. Where this is at most $R_0-3$,
use \eqref{ent24} with $K_Z^0$. On the remaining part use
$K_Z$. The ratio of $G(-r+y,-t)$ to $G(r,t)$ is at most
$e^{\kappa |y|}$, and both functions allow bounded further
changes of arguments from the derivative estimate. For
$r>R_0$ the second portion therefore costs at most
$O(K_Z e^{-R_0/8})$ after normalization. Take $R_0$ large
enough to absorb this term. This proves \eqref{twolong}.
Its constants are uniform when the local ratio bound on
$g$ is fixed. For instance one may use the disc $|w|\le1$
in \eqref{ent24} for the derivatives of $Q_\chi$.
The center moves by at most one and the logarithm in
$r$ changes by at most $\tfrac12\log 3$ after its factor
of one half is included.

\section{Reflection with one divisor fixed}\label{sec:tworef}

\subsection{The conductor series}
For general $k$ let $k_0$ be its cubefree part obtained by reducing
the exponents modulo $3$. Define
\begin{equation}\label{r}
 r=r(k)=\prod_{\substack{p\ne3\\p\mid k_0}}p,\qquad
 L_k^{(3)}(s)=\sum_{(E,3)=1}\frac{\psi_E(k_0)}{(\N E)^s}.
\end{equation}
The latter is the partial Hecke $L$-function of the cubic extension
$K(\sqrt[3]{k_0})/K$. Indeed the action of Frobenius on $\sqrt[3]{k_0}$
gives the displayed symbol. The extension is nontrivial for $k\nsc$,
since a nonrational real cube root of an integer cannot be in $K$.
Outside $3$ the ramified primes are precisely those above $r$, with
conductor exponent one. At $3$ the possible conductors are bounded,
as there are only finitely many local cube classes. Hence the norm of
the conductor is $\ll r^2$.
For $k\nsc$, put $K_k=\Q(\sqrt[3]{k_0})$ and
$L_k(s)=\zeta_{K_k}(s)/\zeta(s)$. In the normal closure
$K(\sqrt[3]{k_0})$ the standard representation of $S_3$ is induced
from either nontrivial cubic character over $K$. Artin formalism
or a comparison of Euler factors identifies $L_k$ with the full
primitive Hecke function corresponding to \eqref{r}. In particular
it is entire. The following explicit form will be important.

\begin{lemma}\label{lem:fe}
Let $D_k$ be the absolute discriminant of $K_k$. We have
\begin{align}
 D_k&=C r^2,\qquad L_k^{(3)}(s)=(1-\epsilon_3\,3^{-s})L_k(s),
 \label{disc}\\
 (C,\epsilon_3)&=
 \begin{cases}
 (3,1),& 3\nmid k_0,\ k_0\equiv\pm1\pmod9,\\
 (27,0),& 3\nmid k_0,\ k_0\not\equiv\pm1\pmod9,\\
 (243,0),&3\mid k_0 .
 \end{cases}\notag
\end{align}
The functional equation is
\begin{equation}\label{fe}
 L_k(s)=D_k^{1/2-s}(2\pi)^{2s-1}
 \frac{\Gamma(1-s)}{\Gamma(s)}L_k(1-s).
\end{equation}
\end{lemma}
\begin{proof}
At $p\mid r$ we can interchange the two exponents $1,2$ of the
cubefree radicand by replacing it by the cubefree part of its square.
The new generator satisfies an Eisenstein cubic at $p$. Thus the
prime is totally and tamely ramified, with discriminant exponent
$2$. At $p\nmid 3k_0$ the polynomial has discriminant prime to $p$.
If $3\mid k_0$, use the same interchange if needed to get an
Eisenstein cubic of discriminant exponent $5$ at $3$.
If $k_0$ is a $3$-adic unit congruent to $e=\pm1$ modulo $3$ but
not modulo $9$, the polynomial $(X+e)^3-k_0$ is Eisenstein at $3$
with discriminant exponent $3$. In each Eisenstein case the root
generates the local ring of integers and the local zeta quotient is
$1$. In the remaining case $k_0$ is a cube in $\Q_3$. This follows by
writing $(e+3t)^3=e+9(t+3et^2+3t^3)$ and using Hensel's lemma.
The local algebra is $\Q_3\times\Q_3(\sqrt{-3})$, giving discriminant
exponent $1$ and the factor $(1-3^{-s})^{-1}$. This proves \eqref{disc}.
The signature of $K_k$ is $(1,1)$. The two completed zeta functions
in the quotient have sign $+1$, and their archimedean quotient is
a constant times $(2\pi)^{-s}\Gamma(s)$. This gives \eqref{fe}.
\end{proof}

For a cube use $k_0=1$, $L_k=\zeta_K$, $C=3$,
$\epsilon_3=1$ and $D_k=3$. Thus \eqref{fe} is valid
also for this choice by the functional equation of
$\zeta_K$. In all cases, for $\real s>1$,
\begin{equation}\label{enlseries}
 \sum_{(E,3)=1}\frac{\psi_E(k)}{(\N E)^s}
 =L_k^{(3)}(s)
 \prod_{\substack{\fp\mid(k),\ \fp\nmid(3k_0)}}
 \left(1-\psi_\fp(k_0)(\N\fp)^{-s}\right).
\end{equation}
This follows by removing the Euler factors at primes of
$k$ no longer present in $k_0$. For a cube the residue
at $s=1$ is
\begin{equation}\label{Ires}
 \rho_K c_K(k),\qquad
 \rho_K=\frac{2\pi}{9\sqrt3},\qquad
 c_K(k)=\prod_{\substack{\fp\mid(k)\\ \fp\nmid(3)}}
                                      (1-1/\N\fp).
\end{equation}
For a noncube there is no pole.

\subsection{An auxiliary sum}
Fix a character $\vartheta$ modulo $m_0$ prime to three whose order
divides three. It may be imprimitive. Let $m_1\mid m_0$ be its
conductor and $I_1$ its primitive parameter, with the unit ideal
allowed. In this subsection $I$ ranges over any subset of
$\mathcal T$ subject to $(\N I,m_0H)=1$. The variable
$a=\N I$ varies with $I$. Let
\[
 \chi_E=\xi\vartheta\psi_{IE},\qquad
 Y=e^{x+y},\quad h=\prod_{p\mid H,\,p\ne3}p,\quad
 h'=\prod_{\ord_p H\not\equiv0\ (3)}p .
\]
We assume $(m_0,H)=1$, since otherwise the sum is zero.
We fix $\xi$ as in Section~\ref{sec:packets}. Here $h$ is a
positive integer, temporarily distinct from the weight in
\eqref{hclass}. For $X\ge1$ take either of the weights
\begin{equation}\label{Xlong}
 W_0(y)=\frac1{\sqrt\pi}\int_{\R}e^{-w^2}\exp(-e^w y)\dd w,
                    \qquad W(y)=\exp(-\log^2 y) .
\end{equation}
The first has transform $\Gamma(s)e^{s^2/4}$ and is bounded
below by a positive constant on $[0,1]$. The second has
transform $\sqrt\pi e^{s^2/4}$. Write $\Omega$ for the
chosen weight. Define
\begin{align}
 \mathscr T={}&\sum_I\sum_{(E,3)=1}\Omega(a^2\N E/X)\chi_E(H)
 P_{\chi_E}(x-\log a,\tau)
       \cl{P_{\chi_E}(y-\log a,\tau)} . \label{twoT}
\end{align}
Denote the sum of residues of the conductor series at one by
$\mathscr C$. Explicitly, for each $I$ restrict the two integer
variables to $Hmn^2\isc$ and replace the conductor sum there by
\[
  (X/a^2)\rho_K\wh\Omega(1)c_K(Hmn^2)
                    \xi(Hmn^2)\vartheta(Hmn^2)\psi_I(Hmn^2)
\]
with $\rho_K,c_K$ as in \eqref{Ires}. For some fixed $c_1>0$
we have
\begin{align}
 |\mathscr C|&\ll_\nu H^\nu X(h')^{-1/2}
              e^{-c_1|x-y|}\,H^{c_1}
                 \sum_I a^{-2},\label{twocube}\\
 |\mathscr C|&\ll_\nu H^\nu X(h')^{-1/2}
                 \sum_I a^{-2}.\notag
\end{align}
Indeed use the harmonic sum and the coprime pair in
\eqref{cube24}. The proof permits the extra factor
$(a_1a_2)^{c_1}$ on extracting the exponential in
$|x-y|$, for any sufficiently small fixed $c_1>0$.
At primes of $h'$ the sum of the two geometric tails
starting at exponent one costs $O(p^{-1/2+c_1})$,
or $O(p^{-1/2})$ for the second assertion. This proves
both estimates for every fixed $\nu>0$.

We work out the reflection of the difference
$\mathscr T-\mathscr C$. We need the entire expression as
well as the bound, since the correction in
Section~\ref{sec:correct23} will combine several such
sums. For fixed $m,n$ let $k=Hmn^2$, and put
$\Delta=hmn/r(k)$. In \eqref{enlseries} expand the finite
product using squarefree ideals $J$ with Möbius signs
$\mu_K(J)$. Write
\begin{equation}\label{tagshort}
      l=\N J,\qquad
      T_J=\prod_{\substack{\fp\mid J\\
                     \fp\ne\bar\fp,\ \bar\fp\nmid J}}\fp ,
                     \qquad t_J=\N T_J .
\end{equation}
Inert primes and conjugate pairs give symbol one on
rational units and can be omitted from $\psi_J(k_0)$.
The scalar conditions include $(m_0a,Hmn)=1$,
$p\mid Hmn$ and $p\nmid3r(k)$ at $p\mid l$.

In the Mellin formula for the conductor sum first use
$\real s=2$, then shift to $\real s=-1$, retaining the
residue already specified. At zero the possible pole
of $\wh\Omega$ is canceled by $L_k^{(3)}(0)=0$. For
$\zeta_K$ this uses the omitted prime above three, and
in the other cases use \eqref{fe}. Apply \eqref{fe} to
the remaining integral, put $v=1-s$ and expand the new
series over $E'$ prime to three. Apart from the Möbius
sign, the original two Gaussian weights with $1/\sqrt{mn}$
and the character coefficients, the exact multiplier in
the integral is
\begin{align}
 &\mathfrak G(v)\left(\frac X{a^2l}\right)^{1-v}
    r(k)^{2v-1} C^{v-1/2}(2\pi)^{1-2v}
    \frac{1-\epsilon_3 3^{v-1}}{1-\epsilon_3 3^{-v}}
                                      (\N E')^{-v},      \label{gammareflect}\\
 &\mathfrak G(v)=\wh\Omega(1-v)
                     \frac{\Gamma(v)}{\Gamma(1-v)} .\notag
\end{align}
Here $C,\epsilon_3$ are given in \eqref{disc}. With
$\Omega=W_0$ one has $\mathfrak G(v)=\Gamma(v)e^{(1-v)^2/4}$,
so there is no pole at $v=1$ or $v=2$.
This explains the cancellation at $s=-1$ on the
new line. In the cube case the pole of $L_k^{(3)}(v)$
at $v=1$ is canceled by $1-3^{v-1}$ before expansion.
After expansion on $\real v=2$ we move the line only for
finite blocks of $E'$.
On the stated scalar conditions the character coefficient
in \eqref{gammareflect} is
\begin{equation}\label{tagF}
                   \xi(k)\psi_F(k_0),
                  \qquad F=I I_1 T_J E'.
\end{equation}
The three factors preceding $E'$ are disjoint in rational
prime support. Indeed the support of $T_J$ divides $Hmn$,
and $\N I_1\mid m_0$. The characters coming from
$I,I_1$ can be evaluated on $k_0$ by coprimality.

\subsection{The principal part}
Project onto those $E'$ for which $\psi_F$ is principal
on the rational integers. Thus the test includes all
three factors in front of $E'$ in \eqref{tagF}.
For a product $T$ of distinct prime ideals over distinct
split primes,
\[
       \#\{E':\N E'\le U,\ \psi_{T E'}\text{ principal}\}
       \ll\sqrt U\prod_{p\mid\N T}(p^{-1/2}+p^{-1}).
\]
At each selected prime one can remove from $E'$ either a
copy of the conjugate or two copies of the selected prime,
since the two exponents in $T E'$ must agree modulo three.
The remaining principal ideal parameter is a rational
integer ideal times an ideal cube. Count these using
$\sum_G(\N G)^{-3/2}<\infty$. This proves the bound.
In \eqref{gammareflect} group $\N E'$ dyadically and
use the lines $\real v=1/4,2$ below and above
$D_k a^2 l/X$, respectively. The two geometric sums
use the count just proved and cost
\[
    \ll \frac{\sqrt X}{a\sqrt l}
          \prod_{p\mid a m_1 t_J}(p^{-1/2}+p^{-1})
\]
for each pair and $J$. Thus after summing in $J$ we have
\[
 \ll \frac{\sqrt X}{a}\ C^{\omega(H)}
                    \prod_{p\mid mn}(1+C/p).
\]
In fact a selected split prime of norm $p$ from $J$ costs
$p^{-1/2}(p^{-1/2}+p^{-1})$, and an inert prime or a pair costs
$p^{-1}$. At the tags from $I,I_1$ each factor is at most one.
The divisor weight in the last display has bounded average
on every box $m\le M,n\le N$ by expanding over divisors
and using $\sum_d C^{\omega(d)}/d^2<\infty$.
The average over the Gaussians in $m,n$ costs $\ll\sqrt Y/a$,
also if one center is negative. To see uniformity in $\tau$,
take absolute values of the original Gaussian weights before
bounding this projection. Sum over $I$ using
$\sum_{I\in\mathcal T}(\N I)^{-2}<\infty$.
In particular the principal contribution to
$\mathscr T-\mathscr C$ is $O_\nu(H^\nu\sqrt{XY})$.

\subsection{The nonprincipal parameters}
In \eqref{gammareflect} substitute $r(k)=hmn/\Delta$.
Put
\[
 U_*=\frac{l h^2Y^2}{Xa^2},\qquad
 U=e^j U_*,\qquad j\in(\log 2)\Z,\qquad
 U\le\N E'<2U.
\]
Thus all the values of $a$ use the same grid for $j$.
For the usual application let $v=\sigma+\ii u$,
$\sigma=1+1/64$ for $j\ge0$ and $\sigma=1-1/64$ for $j<0$.
We allow also $\sigma=1+\theta\pm1/64$ with $0\le\theta\le1$
and the same convention on signs.
Absorbing $(mn)^{2v-1}$ into the Gaussians by completion
of the square leaves centers translated by $\omega_0/2$,
$\omega_0=2\sigma-1$, and heights $\tau-2u,-\tau-2u$.
At this step $\Delta^{-(2v-1)}$ remains in the arithmetic
coefficients. The two factors from the central lengths have
combined modulus $\ll (Y/a^2)^{2\sigma-1}$. Thus the outside
multiplier has modulus
\begin{equation}\label{twofactor}
  \ll (1+|u|)^C e^{-u^2/4}
                \frac{hY}{a^2} U_*^{\sigma-1}U^{-\sigma}.
\end{equation}
All calculations can first be performed with finitely many $I$,
shifting the line for each block in $\N E'$ with fixed $m,n$.
The absolute bounds in $m,n$ for fixed $I,J,E'$ follow from
Gaussian decay, and the sums over $E'$ can initially be
taken on the line $2$. The majorants below are also uniform
under truncation in $I$.

Write $F=(d)G_1^3 F_*$ where $F_*\in\mathcal A$ or
$F_*=(1)$, $d$ is a cubefree positive integer and
$(d)F_*$ is cubefree as an ideal. This decomposition is
unique. First reduce all ideal exponents modulo three,
then at split primes remove the common minimum of the
two exponents and at inert primes the whole exponent.
Here $F_*\ne(1)$ by the projection. Let $B_F=d^2(\N G_1)^3$
and put
\[
 c=(a,\rad B_F),\qquad a'=a/c,\qquad
 b'=\ell_*,\qquad q'_0=\rad(\N F_*).
\]
Every prime of $a'$ occurs in $F_*$ and has a unique orientation
there. Thus $a'\mid q'_0$, even when some primes also divide $b'$.
The new scale is given exactly by
\begin{align}
 V\le q'_0 a'b'<2V,\qquad
 V=\frac{a'}{B_F}\,a m_1 t_J U
  =\frac{m_1 t_J l h^2 Y^2 e^j}{X c B_F}.             \label{twoscale}
\end{align}
In particular it is independent of $a'$. For fixed
$j,J,d,G_1,c$ and a new label, $F_*$ is known and $a=ca'$.
The only possible choices in $I$ occur above the primes of $c$,
and there are at most $2^{\omega(c)}$ of them. Then $F$ determines
$E'$. The unit $F_*$ is excluded by the projection. A nonempty
block has $V>1$.

\subsection{Extracting the inverse factors}\label{sec:pair}
Separate the choices in \eqref{disc}. Let $k=3^j k'$ with
$k'$ a unit at three, using $j$ here just for this valuation.
If $j\not\equiv0\pmod3$, the type is fixed. Otherwise
$k_0\equiv\pm1\bmod9$ is equivalent to $k'\equiv\pm1\bmod9$,
since the omitted unit cube is congruent to $\pm1$.
Consequently we can use a bounded number of characters of
$(\Z/9\Z)^\times/\{\pm1\}$ on $k'$ and a condition on $j$.
Combine these with $\xi$ on the units. The resulting
character $\eta$ away from three is identically one or is
primitive of conductor nine. The associated primitive
character of the new label is $\chi=\eta\psi_{F_*}$.
At three itself keep the local weight including the condition
on $j$, the factor $\psi_F(3)$ to the appropriate power
and any omission from $\xi$. Its absolute value before
the factor from $\Delta$ is bounded by an absolute constant.
These finite expansions are taken on the entire $k'$,
including the unit part of $H$.

Introduce two formal Dirichlet variables $w_1,w_2$ for
$m,n$. At $p\ne3$ put $b=\ord_p m$, $b'=\ord_p n$ and
$i\equiv j_p+b+2b'\pmod3$, $0\le i\le2$. Including the character modulo nine on the unit part of $H$,
the local term subject to the scalar restrictions is
\begin{align}
 &p^{-b w_1-b'w_2}
   p^{-(b+b'+\one_{p\mid H}-\one_{i\ne0})(2v-1)}
   \eta(p)^{j_p+b+2b'}
   \begin{cases}
      1,& i=0,\\
      \psi_F(p),& i=1,\\
      \bar\psi_F(p),& i=2 .
   \end{cases}                                          \label{pairlocal}
\end{align}
The exponent in $\Delta$ is nonnegative. A term with $i=0$
has character value one also at a prime of $\N F$,
since it evaluates the symbol on the cubefree part.
We keep $j_p$ in the exponent of $\eta$ for use in
Section~\ref{sec:correct23}.

The full series of the two integer coefficients is a product of
\begin{equation}\label{packetfactor}
 \frac{L(w_1,\chi)L(w_2,\bar\chi)}
  {L(2w_1,\bar\chi)L(2w_2,\chi)\zeta^{(q)}(w_1+w_2)}
\end{equation}
and a series with coefficients $c_F(k_1,k_2)$, where the other
fixed parameters in the coefficients are suppressed. Here
$\zeta^{(q)}$ omits the primes of the actual conductor
of $\chi$. We use this product as an identity of Dirichlet
coefficients, initially in absolute convergence.
With $\delta=1/64$ the residual series has a common
nonnegative coefficient majorant $c^+(k_1,k_2)$ independent
of $F_*$ and $u$ for each $J,d,G_1,c,\sigma$, satisfying
\begin{align}
 \sum_{k_1,k_2\ge1}\frac{c^+(k_1,k_2)}{(k_1k_2)^{1/2-\delta}}
 &\ll C_1^{\omega(3m_0H)}
  \prod_{\substack{p\mid l\\p\nmid H}}
          C_1p^{-1+2\delta-2\omega_0}
  \prod_{p\mid(l,H)}p^{-\omega_0}
  \prod_{p\mid d\N G_1}(1+C_1p^{-1/2+\delta}).
                                                            \label{respacket}
\end{align}
Here and below $C_1$ in local bounds can be increased by
a fixed factor, independently of the arithmetic parameters.
We measure the local norm by summing the absolute values of
the coefficients at $w_i=1/2-\delta$. At an unramified
prime outside $3m_0H l d\N G_1$ the
series is $1+A+B$ up to terms of norm
$O(p^{-1+2\delta-\omega_0})$, where
$A=\chi(p)p^{-w_1}$, $B=\bar\chi(p)p^{-w_2}$.
The extracted factor is $(1+A)(1+B)(1-AB)$, whose difference
from $1+A+B$ starts in total degree three. Its reciprocal has
bounded norm, by geometric expansion. At a ramified prime in this
range only exponent pairs with difference zero modulo three can
occur. The nonconstant terms have norm
$O(p^{-1+2\delta-2\omega_0})$ and \eqref{packetfactor} is locally
one. These majorants can be taken coefficient by coefficient,
using geometric series and the triangle inequality on the
differences just described. Their product is absolutely convergent.
At $p\mid d\N G_1$ outside $3m_0H l$ the original character
may have an extra omission, and the quotient costs at most
$1+C_1p^{-1/2+\delta}$. At $p\mid l$, $p\nmid H$ the selected
condition forces $i=0$ with $b+b'\ge2$ and the exponent
of $\Delta$ equals $b+b'$. This gives the first product in
\eqref{respacket}. At $p\mid(l,H)$ the exponent of $\Delta$
is at least one. At $p\mid m_0$ or $p\mid a$ enforce
$p\nmid mn$, even if the local character on units is
principal. For $p\mid a'$ both the original and extracted
local factors are then one, and every $p\mid c$ is already
in $d\N G_1$. At the remaining primes dividing $3H$ use
the bounded norms of the local series and of the reciprocal
of the extracted factor. This proves \eqref{respacket}.
The bound can be made simultaneous over all choices of $I$
giving a label by these coefficientwise arguments.

Expanding \eqref{packetfactor} gives precisely
\eqref{pairpacket}, since $\chi^2=\bar\chi$. Each term of
the residual series with outside coefficient
$c_F(k_1,k_2)/\sqrt{k_1k_2}$ has centers and heights
\begin{align}
 &x_1-\log a',\quad x_2-\log a',\qquad
  x_1=x+\omega_0/2-\log(c k_1),\quad
  x_2=y+\omega_0/2-\log(c k_2),\notag\\
 &\hspace{38mm}t_1=\tau-2u,\qquad t_2=-\tau-2u .           \label{twoshift}
\end{align}
The extra shifts from the inverse factors are inside
$\mathcal P_\chi$. At fixed parameters each rearrangement
is justified by Gaussian decay.

\subsection{Summable majorants}
Use
\[
     g(t)=\exp(10^3 B\log^2(A+|t|)),\qquad B\ge1.
\]
We choose $B$ large and then $A$ sufficiently large
depending on $B$. We may assume $|\log g(t+v)-\log g(t)|\le |v|$
for all $t,v$, by bounding the one-sided derivatives.
All constants from uses of this inequality are absolute.
For $\theta=0$ in the choice of $\sigma$ take
$0\le\epsilon<10^{-5}$, and remove from the new pair
the normalization
$\mathcal N_V=V^{1+\epsilon}\sqrt{g(t_1)g(t_2)}$.
Multiplying the bound \eqref{twofactor} by this normalization
gives
\begin{equation}\label{twomaj}
 \ll (1+|u|)^C e^{-u^2/5-|j|/64}\,
          hY\,\frac{m_1t_J}{c B_F}\,V^\epsilon g(\tau).
\end{equation}
Indeed the quotient of the height weights is at most $e^{2|u|}$.
It can be summed against $c^+(k_1,k_2)/\sqrt{k_1k_2}$, including
the multiplicity $2^{\omega(c)}$, with all fixed polynomial
moments of
\[
 \mathcal D=1+|j|+u^2+\log(l B_F k_1 k_2)
\]
at a total cost
\begin{equation}\label{twonorm}
 \ll (m_0 H)^\nu m_0 hY X^\epsilon
            \max(1,Y/X)^{2\epsilon}g(\tau).
\end{equation}
Here $\nu=1/16$. In fact the summation allows the extra
weight $\exp(\mathcal D/2048)$. To see this, use
\eqref{twoscale} for $V^\epsilon$. Outside $3m_0H$ a
single selected split prime from $J$ costs at most
\[
             C_1 p^{-2\omega_0+2\delta+2\epsilon+1/2048}
\]
by \eqref{respacket}, including $t_J$. A pair or inert prime
costs less, allowing $l$ in the small powers. These factors
are summable since $\omega_0\ge31/32$. For the sums over
$d,G_1$ use the absolute convergence of
\[
    \sum_{d,G_1}
       \frac{\prod_{p\mid d\N G_1}(1+C_1 p^{-1/2+\delta})}
                  {(d^2(\N G_1)^3)^{1-1/2048}} .
\]
The sum over $c\mid\rad B_F$ costs at most
$\prod_{p\mid B_F}(1+2/p)$. At $p\mid H$ the factor $t_J$
together with $p^{-\omega_0}$ when selected costs at most
$p^{1/32}$. The extra factors $l,t_J$ in the small powers
give at most $p^{3\epsilon+2/2048}$, and the factor from $h^{2\epsilon}$
is $p^{2\epsilon}$. The remaining constants per prime of
$3m_0H$ and the factor $m_1^\epsilon$ are covered by the stated
power $\nu$. Finally \eqref{twoscale} and \eqref{twoshift}
give $\mathcal L_0\ll\mathcal H+\mathcal D$ at the new
scale, where
\begin{align*}
 \mathcal H&=A+|\tau|+\log(m_0H)+|x-\tfrac12\log X|
                                +|y-\tfrac12\log X|,\\
 \mathcal L_0&=A+|t_1|+|t_2|+|r_1|+|r_2|.
\end{align*}
Here $r_i$ is computed at scale $V$. Consequently if $J_*$
is any bound for the left side of \eqref{pair23} divided by
$\mathcal N_Z\mathcal L_0^{48}$ on all scales, then
\begin{align}
 |\mathscr T-\mathscr C|
 &\ll (m_0 H)^\nu \big[
     \sqrt{X Y}+J_* m_0 h Y X^\epsilon
       \max(1,Y/X)^{2\epsilon}g(\tau)\mathcal H^{48}\big].
                                                        \label{twoaux}
\end{align}
We next prove the requisite bound for $J_*$.

\section{Two mean values and the long inverse sums}\label{sec:two}

\subsection{Removing a power loss by enlarging the scale}
First we show, for each $\nu>0$, uniformly in $x,t,Z$,
\begin{equation}\label{first24}
  \mathscr S(Z,x,t)\ll_\nu Z^{1+\nu}(2+|t|)^{C_\nu}.
\end{equation}
Suppose this estimate holds with exponent $1+\theta$,
$0<\theta\le1$. We can start at $\theta=1$.
Indeed the number of labels is $\ll_\ep Z^{1+\ep}$
by the divisor bound and the number of ideals of norm
$\le2Z$, and a squared polynomial is
$\ll_\ep Z^{1/2+\ep}(2+|t|)^2$ by \eqref{polymellin}
and convexity.

Set $\theta_1=\theta/(1+\theta)$, and suppose $r\le R_0$.
Take $H=m_0=1$, $\Omega=W_0$, $x=y$, $\tau=t$,
$X=2Z^{1+\theta_1}$. By \eqref{twoparam} and positivity
we may enlarge to \eqref{twoT} summed over $\xi$ and all $I$.
Here $Y=e^{2x}\ll ZT'$, where $T'=1+|t|$.
The residue and the principal projection cost $O(X+\sqrt{XY})$.

In the other terms use $\sigma=1+\theta\pm1/64$
in \eqref{twofactor}. At scale $V$ each of the centers in
\eqref{twoshift} is at most $x+2$. The assumed estimate and
Cauchy--Schwarz bound the sum over the new labels of the
absolute values of \eqref{pairpacket} by
\[
         \ll V^{1+\theta}(2+|t|+|u|)^C\log^3(10Z).
\]
Indeed sum the three harmonic weights up to
$\log(l_i^2c)\le C_1\log(10ZT')$ with fixed $C_1$ large.
Beyond this range use Gaussian decay of at least one factor
and the elementary bounds after \eqref{polymellin}.
Grouping the logarithms into unit intervals shows that the
extra tail is negligible, since the other factor has size
at most $O(1+\exp(x/2))$ and $V^{1+\theta}$ covers the
number of labels. The powers of $\log(2+|t|)$ have been
absorbed into the height bound.

Multiplying by \eqref{twofactor} and using \eqref{twoscale},
the factors depending on the principal scales and the
arithmetic parameters are
\[
      Y(Y^2/X)^\theta\,e^{-|j|/64}
      \frac{t_J^{1+\theta}l^\theta}{(c B_F)^{1+\theta}} .
\]
In fact $e^{\theta j}$ from $V^\theta$ cancels the extra
$e^{-\theta j}$ from $\sigma-1$. The summation at
\eqref{twonorm} remains valid. At any prime of $l$ the
extra cost $(l t_J)^\theta$ is at most $p^{2\theta}$
locally and the increase in $\omega_0$ in \eqref{respacket}
saves $p^{4\theta}$. The integral over $u$ absorbs all
fixed polynomial losses. The resulting bound, including
the two earlier contributions, is
\[
 \ll (2+|t|)^C\log^3(10Z)
      \big(Z^{1+\theta_1}+Z(Z^{1-\theta_1})^\theta\big).
\]
The two exponents agree. Apply \eqref{twolong} at each
$Z$ with $G=1$ and $g(t)=(2+|t|)^{C'}$ for $C'$ large
enough. The supremum is finite by convexity, and the
implied constants are uniform in $Z$. The choice of $R_0$
here can be made after fixing $C'$, since in the preceding
bounds enlarging $R_0$ only changes the implied constant.
This proves the assumed estimate for every exponent
$1+\theta'$ with $\theta'>\theta_1$. For example iteration
of $\theta'=(\theta+\theta_1)/2$ gives \eqref{first24}.

\subsection{Setting up the suprema}
Use $g(t)$ of Section~\ref{sec:tworef},
$G(r,t)=T^{-80}+e^{-\kappa|r|}$ and
$0<\epsilon<10^{-5}$. Put
\begin{align*}
 K&=\sup_{Z,x,t}\frac{\mathscr S(Z,x,t)}
                            {Z^{1+\epsilon}g(t)G(r,t)},\\
 J_*&=\sup_{Z,x_1,x_2,t_1,t_2}
       \frac{\sum_{\mathcal B_Z}
        |\mathcal P_\chi(x_1-\log a,x_2-\log a;t_1,t_2)|}
              {\mathcal N_Z\mathcal L_0^{48}} .
\end{align*}
In Sections~\ref{sec:two} and~\ref{sec:correct23} we
use $K$ for this supremum.
The suprema are finite for fixed $\epsilon,A$ by
\eqref{first24} with $\nu=\epsilon/2$. For $J_*$ use
the preceding harmonic estimate with the logarithms
cut off at $C(1+\log(10Z)+\mathcal L_0)$, followed by
Gaussian decay as above. Let $K^0$ denote the first
supremum restricted to $r\le R_0$. The immediate goal is
\begin{equation}\label{rel23}
              K\ll1+K^0,\qquad J_*\ll1+K
\end{equation}
uniformly in $\epsilon$, $B\ge1$ and sufficiently large
$A$ in terms of $B$. The first assertion follows from
\eqref{twolong}. The second requires the next truncation.

\subsection{A cutoff for the three inverse variables}\label{sec:partition}
Take a smooth partition by translates of a fixed function
supported on $[-2,2]$ in each of the two logarithms
$\log(l_i^2c)$ in \eqref{pairpacket}. Use cell indices
$J_i\ge-2$ and set $S=1+\max(0,J_1,J_2)$. For $C_2$
large enough we claim that the contribution to the
numerator of $J_*$ of the cells with $S>S_0$, even with
absolute values after summing within each cell, is
\begin{equation}\label{twotail}
       \ll (1+K+J_*)\mathcal N_Z\exp(-c_2\sqrt{S_0}),
\end{equation}
provided
\begin{equation}\label{tail23}
     S_0\ge C_2(1+|r_1|+|r_2|),\qquad
                S_0\ge C_2\log^2(2+\mathcal L_0).
\end{equation}
In particular $S_0=2C_2\mathcal L_0$ is allowed for large $A$.
The notation $\mathcal L_0$ refers to the initial arguments,
before subtracting the two logarithms.

In the cell let $z=x_i$, $t=t_i$ for either $i$, and use a
dyadic variable $l\asymp L_1$ in the $i$th inverse character sum.
Write $d_0$ for the third variable called $c$ in \eqref{pairpacket}.
For arbitrary coefficients $|\alpha_l|\le1$ we have
\begin{align}
 &\sum_{\mathcal B_Z}\left|
  \sum_{l\asymp L_1}\frac{\mu(l)\bar\chi(l)\alpha_l}{l}
      P_\chi(z-\log(a l^2d_0),t)\right|^2                 \notag\\
 &\qquad\ll (1+J_*) Z^{1+\epsilon}g(t)
          (S+\mathcal L_0)^{C_3}
               e^{C_3(1+|r_1|+|r_2|)} L_1^{-1/2}.       \label{twoell}
\end{align}
Here $L_1,d_0\ge1$, $\log(L_1d_0)\le S+5$.
The estimate holds for $\bar\chi$ in place of $\chi$ as well.
Use \eqref{twoparam} to enlarge the entire positive square to
the sum with $W_0$ of \eqref{Xlong} at $X=2Z$, fixing $\xi$ and
then summing in $I,E$. Upon expansion the two indices $l,l'$
give $H=l^2 l'$ and $m_0=1$ in \eqref{twoT}. The restriction
$(a,H)=1$ is automatic. For squarefree indices the factors obey
$h'\!=ll'/(l,l')^2$, $h\le ll'$, and
\[
 Y=\frac{e^{2z}}{l^2(l')^2 d_0^2}
   \ll Z(1+|t|)e^{2r_i} L_1^{-4}d_0^{-2}.
\]
In \eqref{twocube} without the exponential use
$\sum_{l,l'\asymp L_1}(l,l')\ll L_1^2\log(2L_1)$.
In \eqref{twoaux}, the scale powers in the last term cost
$O(Z^\epsilon(1+|t|)^{2\epsilon}e^{4\epsilon |r_i|})$.
The harmonic weights and $(l^2l')^{1/16}$ thus give
\eqref{twoell} since $-1+3/16<-1/2$.

For the second estimate let $d\mid d_0$ and $b_0=\rad d$.
Then for $\log(l d_0)\le S+5$,
\begin{align}
 &\sum_{\substack{\mathcal B_Z\\ b_0\mid q}}
    |P_\chi(z-\log(a l^2 d_0),t)|^2                         \notag\\
 &\qquad\ll (1+J_*) Z^{1+\epsilon}g(t)
        (S+\mathcal L_0)^{C_3}e^{C_3(1+|r_1|+|r_2|)} b_0^{-1/2}.
                                                          \label{twozero}
\end{align}
Here $q$ is the actual conductor. Remove the factor at three
from $b_0$ at bounded cost. Fix the primitive character at $b_0$
and $a_0=(a,b_0)$, $b_1=(b,b_0)$. There are at most
$8^{\omega(b_0)}$ choices. The label obtained by deleting these
primes has scale $Z/(b_0a_0b_1)$ and center reduced by
$\log a_0$. If its primitive component is the unit ideal we
still have the parametrization \eqref{twoparam} with both
remaining divisors one. Thus positivity and \eqref{twoT}
apply with $X=2Z/(b_0a_0b_1)$, $m_0=b_0$, $H=1$. Retain
$(a/a_0,b_0)=1$ on the new first divisor. A nonempty case has
$X\ge1$. Now
\[
 X\le 2Z/b_0,\qquad
 Y\le Z(1+|t|)e^{2r_i}/(a_0^2 d_0^2),\qquad d_0\ge b_0.
\]
In particular $Y/X\ll(1+|t|)e^{2r_i}$ because $b_1\le b_0$.
Use \eqref{twocube} and \eqref{twoaux} and sum over the choices.
This proves \eqref{twozero}.

To establish \eqref{twotail}, when $\log d_0\le S/3$ at least
one $\log l_i\ge S/4$ for large $S$. At fixed $d_0$ both
indices lie in a bounded number of dyadic ranges in the cell.
Apply \eqref{twoell} to the two sums and use Cauchy--Schwarz.
This gives an exponential saving in $S$ on taking $C_2$ large.
If $\log d_0>S/3$, expand
\[
 \mu(d_0)\one_{(d_0,q)=1}
            =\sum_{de=d_0,\ \rad d\mid q}\mu(e).
\]
When $\log d>S/6$ use \eqref{twozero}, Cauchy--Schwarz and
$\sum_{d>\exp(S/6)}1/(d\sqrt{\rad d})\ll e^{-S/24}$.
The remaining harmonic sums cost at most powers of $S$.
We can again take $C_2$ large. Finally if $\log d\le S/6$,
then $\log e>S/6$. Sum $\mu(e)/e$ by partial summation,
using $\sum_{e>L}\mu(e)/e\ll\exp(-c\sqrt{\log L})$ by
the classical prime number theorem. The products of the
two polynomials with their cutoffs and their derivatives with
respect to $\log e$ have absolute sum over labels
$\ll K\mathcal N_Z(S+\mathcal L_0)^{C_4}$ by the derivative
bound, including the possible factors $1+|t_i|$. The interval
in $\log e$ has length $O(S)$ and the partial sums save
$\exp(-c\sqrt S)$. The other harmonic sums and the number of
cells at this $S$ cost only powers of $S$. Summing all three
bounds proves \eqref{twotail}.
In the first two cases take $C_2$ large enough to absorb
the exponential in $|r_1|+|r_2|$ into part of the exponential
saving in $S$. In the last case there is only polynomial
dependence on $\mathcal L_0$. By \eqref{tail23} we can
absorb this in $\exp(c\sqrt S/2)$ by choosing $C_2$
sufficiently large. The bound for the sum over
$d$ above follows by inserting $d^{1/4}\exp(-S/24)$
and using the convergence of $\sum_d d^{-3/4}/\sqrt{\rad d}$.

For $S\le 2C_2\mathcal L_0$ sum the three harmonic weights
absolutely and use $K$ for each polynomial. This costs
$O(K\mathcal N_Z\mathcal L_0^3)$, since $G\le2$.
Divide by the normalization in $J_*$ and absorb its
contribution on the right of \eqref{twotail} by taking
$A$ sufficiently large. This proves \eqref{rel23}.

\section{Cancelling the two inverse character factors}\label{sec:correct23}

In this section we finish the proof of
Theorem~\ref{thm:ht23}. First we control a multiplicity
from prime divisors of the conductor, to deal with the
omissions in the inverse zeta factor. We then construct
a finite sum whose reflection has no first-degree term
at large primes in either inverse character factor.

\subsection{A prime in the conductor}\label{sec:mark23}
For a prime range $P\le p<2P$ define
\[
     N_P(q_0)=\#\{p\mid q_0:P\le p<2P\},\qquad
     r(b)=N_P(b),\qquad m(q_0,b)=N_P(q_0)-r(b).
\]
For $T=A+|t|$, $P\ge T^{C_6}$ with $C_6$ sufficiently large
and $e^{2z}\le VP^{5/4}$ we claim
\begin{align}
 &\sum_{\mathcal B_V}N_P(q_0)
       \sup_{|w|\le 2}|P_\chi(z+w-\log a,t)|^2
       \ll (1+K)V^{1+\epsilon}g(t)P^{9/10}.              \label{mark23}
\end{align}
Here $w$ is real. Without $N_P$ we have the upper bound
$O(K V^{1+\epsilon}g(t))$ by definition and \eqref{ent24}.
Both estimates allow any fixed bounded interval for $w$.

On $r(b)>P^{1/10}$ count a prime of $b$ in this range
in every possible way and divide by $P^{1/10}$. Delete
that prime from $b$. Equivalently in $F_*$ replace a
squared prime by its conjugate to exponent one. This
does not affect $q_0,\chi$ or $a$, even if $p\mid a$,
since the two divisors are independent. The new scale
is between $V/(2P)$ and $2V/P$ and there are at most
$2P$ choices for the deleted prime. Thus the sum without
$N_P$ on this part saves a factor $P^{-1/10}$, which
suffices since $N_P\le2P$. For $r(b)\le P^{1/10}$ we
need only estimate $m(q_0,b)$. Write $m=m(q_0,b)$.

To bound the fifth moment of $m$ in this weighted sum,
choose five distinct primes counted by $m$ without regard
to order. Insert all five primes into $b$, preserving
$a,q_0,\chi$, by changing each prime to the square of
its conjugate. The resulting labels obey
\[
           VP^5\le q_0 a b'<64 V P^5,\qquad
                       1\le r(b')\le P^{1/10}+5 .
\]
For a given new label the number of preimages including
the prime choices is at most $\binom{r(b')}{5}\ll P^{1/2}$.
We bound the sum of squared suprema on these new scales
with $r(b')>0$.

Choose one $p\mid b'$ in the range and remove its squared
ideal from $F_*$. Put $a_p=(a,p)$ and delete $a_p$ from
$a$ as well. Fix the orientation at $p$, hence a character
$\vartheta$ modulo $p$. Enlarge by \eqref{twoparam} and
positivity with $\Omega=W_0$, which is bounded below on
$[1,64]$. In \eqref{twoT} use
\[
 X=VP^5/(p^2a_p),\quad m_0=p,\quad H=1,\quad
            x=y=z-\log a_p,\quad \tau=t .
\]
The remaining first divisors are prime to $p$ and the actual
center is $x-\log(a/a_p)=z-\log a$. The possible unit
parameter is included. For fixed $p,a_p,\vartheta$ the
remaining label determines the original new label.
The supremum costs only bounded translates of $x,t$ by
\eqref{ent24}. In \eqref{twoaux} we have
$Y\ll VP^{5/4}/a_p^2$ and $Y/X\ll1$. Uniformly down
to $Y=0$ as a limit, the bound
\[
 p^{1+1/16}Y\mathcal H^{48}
     \ll V P^{5/4+1+1/16}(T+\log P)^{48}\ll V P^{5/2}
\]
follows from boundedness of $u(1+|\log u|)^{48}$ for
$0<u\ll1$ and the choice of $C_6$.
As $X^\epsilon\ll V^\epsilon P^{3\epsilon}$, the estimates
\eqref{twocube}, \eqref{twoaux} and \eqref{rel23} give
$O((1+K)V^{1+\epsilon}g(t)P^3)$ per choice of the prime,
orientation and $a_p$. There are $O(P)$ such choices.
Including the preimage bound, the weighted sum with
$\binom m5$ in place of $N_P$ on $r(b)\le P^{1/10}$ is
\[
               \ll (1+K)V^{1+\epsilon}g(t)P^{9/2}.
\]
Use $m^5\ll 1+\binom m5$ and Hölder with the unweighted
bound. This proves \eqref{mark23}.

In the remaining proof of Theorem~\ref{thm:ht23} put
$D=B\log^2 T$. This temporary use of $D$ refers only
to the height. Thus $g(t)=e^{1000D}$. Below, we take
$B$ sufficiently large after fixing the absolute exponents
$C_6,C_7,C_8,C_9,C_*$, and finally take $A$ large enough
in terms of these choices. In choosing the exponents
we use only $\log^2 T\le D\le T^{1/2}$ and the uniform
bounds already proved, apart from the specified savings
in $\sqrt D$ and $D/\log T$ which are enforced at the
end by increasing $B$.

\subsection{Adding corrections on the original side}

To bound $K^0$ we can assume $\log Z\ge100D$. Otherwise
\eqref{polymellin} and convexity give the result with
the required normalization. For example the label count
is $\ll Z^2$ and a single squared polynomial is
$\ll Z(2+|t|)^2$. Henceforth take $r\le R_0$, and put
\[
       X=2Ze^{2D},\qquad Y=e^{2x}=ZT'e^{2r},\qquad
       P_*=T^{C_*}
\]
where $C_*$ will be fixed sufficiently large. Use $W_0$ of
\eqref{Xlong}. The original positive enlargement for
$\mathscr S$ is \eqref{twoT} with $\vartheta=1$ of modulus
one, $H=1$, $y=x$, $\tau=t$, summed over the values of $\xi$.
Constants in majorizing the positive sum by this enlargement
are absolute, since $W_0$ is bounded below on $[0,1]$.

We first dispose of $r<-200\log T$. As in
Section~\ref{sec:tworef}, $V/Z\ll l t_J e^{|j|}$ in
\eqref{twoscale}, since $Y^2/(XZ)\ll1$. Thus we can use
$Z^\epsilon$ in \eqref{twonorm} in place of the displayed
scale powers. The cube and principal terms cost
$O(X+\sqrt{XY})$. For the other terms use $J_*$ directly.
Dividing by $Z^{1+\epsilon}g(t)G(r,t)$ gives
\[
      O(1)+O\big((1+K)T^{81} e^{2r}(T+|r|)^{48}\big),
\]
which suffices. We therefore suppose
$-200\log T\le r\le R_0$.

For squarefree $d_1,d_2$ with
\[
        d_0=d_1d_2\le e^{8D},\qquad (d_1,d_2)=1,\qquad
                 p\mid d_0\ \Longrightarrow\ p>P_* ,
\]
write $\mathscr T[d_1,d_2]$ for \eqref{twoT} with
\begin{equation}\label{orig23}
   X_d=X/d_0^2,\qquad x_d=x-2\log d_1,\qquad
   y_d=x-2\log d_2,\qquad H=d_1^2d_2 .
\end{equation}
The sum over $\xi$ is understood, and all $I$ are included
since the twist already imposes $(a,H)=1$.
In particular $\mathscr T[1,1]$ is the desired enlargement.
The corrected sum is
\[
                         \mathscr T^+=
         \sum_{d_1,d_2}\mathscr T[d_1,d_2].
\]
We use no positivity of $\mathscr T^+$. We first bound the
absolute cost of adding the terms other than $(1,1)$, and
then estimate their sum together with $(1,1)$ after reflection.

For the first bound use Cauchy--Schwarz on the original side,
dropping the twist. In the two positive expressions the
scales are $X_d$ and $Y_i=Y/d_i^4$ for $i=1,2$, with
$X_d>1$. The bounds for each of them are
\begin{equation}\label{pay23}
       \ll Ze^{3D}
          +(1+K)Y_i Z^\epsilon d_0^{2\epsilon}
                                  g(t) T^{48}.
\end{equation}
Indeed use \eqref{twocube} and \eqref{twoaux} with $H=1$.
For the powers with $\epsilon$ use directly
$Y_i^2/(X_dZ)\ll d_0^2$ in \eqref{twoscale}.
The normalization $\mathcal H$ is $O(T)$.
The term from taking the second part of \eqref{pay23}
in both factors of Cauchy--Schwarz involves
$\sqrt{Y_1Y_2}=Y/d_0^2$. Consequently the sum of these
terms for $d_0>1$ is
\[
        \ll (1+K)Z^{1+\epsilon}g(t)T^{49} P_*^{-1/2}.
\]
We used $\sum_{d>P_*}2^{\omega(d)}d^{-2+2\epsilon}
\ll P_*^{-1/2}$. The other terms sum to
$O((1+\sqrt{K})Z^{1+\epsilon}e^{40D}\sqrt{g(t)})$,
even counting all pairs trivially. This follows from
$d_0\le e^{8D}$, $Y\ll ZT$ and the first term of
\eqref{pay23}. Hence for $C_*$ large
\begin{equation}\label{paid23}
 |\mathscr T^+-\mathscr T[1,1]|
          \ll (1+K) Z^{1+\epsilon}g(t)T^{-100}.
\end{equation}
The same trivial count with \eqref{twocube} and the
principal estimate in \eqref{twoaux} bounds the sum of
the residues and principal projections in $\mathscr T^+$
by $O(Ze^{40D})$.

\subsection{The common scale after reflection}

For the remaining terms apply the calculation in
Section~\ref{sec:tworef}, keeping all complex phases until
the sum over $d_1,d_2$ has been formed. Only in this
argument denote the rational integer in $F=(d)G_1^3F_*$
by $d_F$, to distinguish it from $d_i$. Since
$h=d_0$ in that calculation, we have the
following exact identities.
\begin{align}
 U_*&=\frac{l d_0^2 (Y/d_0^2)^2}{X_d a^2}
                   =\frac{lY^2}{Xa^2},\qquad
 V=\frac{t_J lY^2e^j}{Xc B_F},                          \label{common23}\\
 (X_d/X)^{1-v}d_0^{\,2v-1}(d_0^{-2})^{2v-1}
             &=1/d_0.                                   \label{phase23}
\end{align}
In particular the blocks for $E'$ and the map to the new
labels are independent of $d_i$. The first equality uses
the product $Y/d_0^2$ of the two new lengths before division
by $a$. To verify the phase in \eqref{phase23} put
$v=\sigma+\ii u$, $\omega_0=2\sigma-1$. For a center $z$
and height $t$ the identity used in completing the square is
\begin{align*}
 m^{2v-1}e^{-(\log m-z)^2-\ii t(\log m-z)}
    ={}&e^{(2v-1)z+\omega_0^2/4-\ii(t-2u)\omega_0/2}\\
       &{}\times
         e^{-(\log m-z-\omega_0/2)^2
                 -\ii(t-2u)(\log m-z-\omega_0/2)}.
\end{align*}
Thus translating the two centers as in \eqref{orig23}
changes their outside factors by exactly $(d_0^{-2})^{2v-1}$.
The other two factors in \eqref{phase23} come from the
conductor scale and the radical. There is no remaining
phase depending on $d_i$ from these operations.

For the new pair denote the two centers before subtracting
$\log a'$ and $2\log d_i$ by
\[
      x_i=x+\omega_0/2-\log(c k_i),\quad
      t_1=t-2u,\quad t_2=-t-2u,\qquad
      D_i=x_i-\tfrac12\log(V(1+|t_i|)).
\]
As in Section~\ref{sec:tworef} we have
\begin{equation}\label{Di23}
       D_i=\tfrac12\log(X/(YT'))+O(\mathcal D)
                  =D+O(\log T+\mathcal D).
\end{equation}
Here $\mathcal D=1+|j|+u^2+\log(l B_F k_1 k_2)$ as
previously. The dependence on $d_i$ remaining in the
arithmetic coefficients is described next.

\medskip
\noindent\emph{Uniform summation over the tags.}
The majorant \eqref{twomaj} now has the extra factor $1/d_0$
by \eqref{phase23}, with $h=m_1=1$ in the other factors. Apart from $1/d_0$, the exponential summability
in $\mathcal D$ holds at cost $\ll C^{\omega(d_0)}$,
with a fixed absolute $C$. We check the potentially large
local factor when $p\mid(d_0,l)$. The selection in $J$ forces
$p\nmid r(k)$, where $k=Hmn^2$. Since the exponent from
$H$ is nonzero modulo three, we must have $p\mid mn$.
The exponent of $\Delta$ is now $1+\ord_p(mn)$, at least
two. Thus the local norm before the factor $t_J$ is
$O(p^{-1/2+1/64-2\omega_0})$, by the geometric sum at
$1/2-1/64$ used for \eqref{respacket}. It allows $t_J$ and
the extra small powers of $l$ in the majorant. For
$p\mid d_0$, $p\nmid l$ the local norm is $O(1)$.
The other primes were treated in Section~\ref{sec:tworef}.
This proves the assertion, with $Z^\epsilon$ in
\eqref{twonorm} by \eqref{common23}. In particular we can
retain a factor $\exp(c_0\mathcal D)$ for some $c_0>0$.
The elementary bound
\begin{equation}\label{logcost23}
          \sum_{d\le e^{8D}}\frac{C^{\omega(d)}}{d}
                         \ll_C (1+D)^{C'}
\end{equation}
will be used for any fixed $C$. It follows from the Euler
product and Mertens' bound. Ordered splittings of a squarefree
$d$ are allowed on increasing $C$.

Use $J_*$ on $\mathcal D>C_7\log T$. The argument
$\mathcal L_0$ for the new pair, including the translations
by $-2\log d_i$, is $O(T+\mathcal D)$. The summability just
proved, \eqref{rel23} and \eqref{logcost23} show that these
terms cost
\[
        \ll (1+K)Z^{1+\epsilon}g(t)T^{-100}
\]
on fixing $C_7$ sufficiently large. Choose $C_*>2C_7+10$.
In the retained range every prime dividing $d_0$ is coprime
to $3lB_F k_1 k_2$. In particular none of these primes
occurs among the residual indices $k_i$.

\medskip
\noindent\emph{The coefficients at the correcting primes.}
At any $p\mid d_0$ in this range only the constant coefficient
of the local quotient by \eqref{packetfactor} is used.
If $p\mid d_1$ it is $\bar\chi(p)$, and if $p\mid d_2$
it is $\chi(p)$, where $\chi$ is the new primitive character.
Indeed the exponent $i$ in \eqref{pairlocal} at $m,n$
prime to $p$ is two or one respectively. The character modulo
nine used in splitting the type is included in $\chi$,
since it is evaluated on the whole unit part of $Hmn^2$.
The constant of the extracted factor is one.
If $p\mid a$, the original restriction gives zero, consistent
with this formula because $p\nmid B_F$ implies $p\mid a'$
and $\chi(p)=0$. More generally at $p\mid\N F_*$ the
constant is zero for either nonzero exponent. A possible
extra omission from $d_F,G_1$ has been excluded by
$p\nmid B_F$. All other coefficients and restrictions
are the same as for $d_0=1$. The principal projection did
not depend on $H$ before the scalar conditions were imposed,
since its test is on $\psi_{I T_J E'}$.

Thus in this range, for each choice of the other indices,
we have exactly the sum
\begin{align}
 \sum_{d_1,d_2}\frac{\bar\chi(d_1)\chi(d_2)}{d_1d_2}\,
   \mathcal P_\chi(x_1-\log a'-2\log d_1,
                    x_2-\log a'-2\log d_2;t_1,t_2).
                                                           \label{corrected23}
\end{align}
It is multiplied by the coefficients for $d_0=1$, which
can depend on the label. After forming \eqref{corrected23}
we may take absolute values and use their common majorant.
A restriction on the new labels independent of $d_i$ only
decreases the resulting upper bounds.

\subsection{Cancellation in the corrected sum}

We prove that the sum of the absolute values of
\eqref{corrected23} over the new labels is
\begin{equation}\label{core23}
                    \ll (1+K)\mathcal N_V T^{-3}.
\end{equation}
Throughout this calculation $D_i=D+O(\log T)$ by \eqref{Di23}
and $A+|t_i|\asymp T$. We keep the dependence of $\mathcal N_V$
on the two actual heights. All estimates below are for sums
of absolute values over labels after the specified scalar
sums have been formed.

Use letters $l_1,l_2,c_0$ for the inverse variables in
\eqref{pairpacket}, reserving $c$ for \eqref{common23}.
Apply the smooth partition of Section~\ref{sec:partition}
to the two \emph{total} logarithms
\begin{equation}\label{total23}
      y_i=\log((d_i l_i)^2c_0),\qquad
                  |y_i-J_i|\le2 .
\end{equation}
For each fixed $d_1,d_2$ these are the old cells with indices
translated by $-2\log d_i$. Nonintegral translates are allowed
in \eqref{twotail}, since its estimates are uniform over bounded
translations of the cutoff functions and there are a bounded
number of cells per unit interval in each variable.
For the portion $\max J_i>C_8 D$ use \eqref{twotail}
with \eqref{tail23} at the translated centers. Indeed
$2\log d_i\le16D$, the new displacements have absolute
value $\le18D$, and $\mathcal L_0\ll T$. With $C_8$ fixed
sufficiently large both conditions of \eqref{tail23}
hold with $S_0=(C_8-18)D$. The saving from
\eqref{twotail} is $\exp(-c\sqrt D)$, also after
summation over $d_1,d_2$ by \eqref{logcost23} on
decreasing $c$. It suffices to take $c\sqrt B>10$.
Here \eqref{twotail} is a bound with absolute values after
each cell, so we can use a subset of these cells.

In the remaining cells the absolute cost of all five harmonic
sums is $O((1+D)^5)$. If either $|J_i-D_i|>C_9\log T$,
Cauchy--Schwarz over labels and the definition of $K$ give
a saving $O(T^{-30})$ from that factor. Indeed at each
fixed index use $G(D_i-y_i,t_i)^{1/2}$ and take $C_9$ large
in terms of $\kappa$. This proves \eqref{core23} for these
cells without using the signs. We are left with
$J_i=D+O(\log T)$ for both $i$. All choices of $C_7,C_8,C_9$
can be made before the final choice of $C_*$.

Now the restriction $d_1d_2\le e^{8D}$ is automatic by
\eqref{total23} since both $y_i\le 2D$ for large $A$.
At fixed $c_0$ group by $n_i=d_i l_i$. In formal local
variables $X_1,X_2$ counting the prime exponents in
$n_1,n_2$, the coefficients before the harmonic weights
are those of
\begin{align}
 (1-\bar\chi(p)X_1)(1-\chi(p)X_2)
    \big(1+\one_{p>P_*}(\bar\chi(p)X_1+\chi(p)X_2)\big).
                                                          \label{cancel23}
\end{align}
The last factor is exactly the condition that $d_1,d_2$
be squarefree and coprime, using \eqref{phase23}.
In particular at $p>P_*$ both linear coefficients have
vanished, including when the character is ramified.
All terms with any such prime now cost
\[
      \ll K\mathcal N_V (1+D)(1+\log P_*)^C/P_* .
\]
For this bound use the absolute majorant of \eqref{cancel23}
at $X_i=1/p$ after cancellation, costing $1+O(p^{-2})$
there, and the first two factors at smaller primes.
The factor $1+D$ bounds the harmonic sum over $c_0$.
The norms of the two polynomials at fixed indices cost
$O(K\mathcal N_V)$ by Cauchy--Schwarz. The estimate is
uniform since we used majorants independent of the label.

For the remaining terms $n_i$ have only prime divisors
$\le P_*$. We can discard $n_i>\exp(D/10)$ for either
$i$, at a cost $\ll K\mathcal N_V T^{-5}$.
In fact
\begin{equation}\label{smoothnum23}
 \sum_{\substack{n>e^{D/10}\\p\mid n\Rightarrow p\le P_*}}
                   \frac1n
   \ll (1+\log P_*)^{C} \exp\big(-D/(10\log P_*)\big)
\end{equation}
by inserting $(n e^{-D/10})^{1/\log P_*}$ and using the
Euler product. The exponential is $T^{-B/(10C_*)}$.
Take $B>1000 C_*$, allowing for all remaining harmonic
sums and cell counts here and below. This leaves $\log c_0>D/2$ by
\eqref{total23}. Use the exact identity
\[
 \mu(c_0)\one_{(c_0,q)=1}
       =\sum_{\substack{be=c_0\\\rad b\mid q}}\mu(e).
\]
When $\log e>D/5$ use partial summation in $e$ as in
\eqref{twotail}. In detail, for fixed $b,n_1,n_2$ and a
cell, the weight consists of the two smooth cutoffs times
the two polynomials with the indicated translations in
$\log e$. The sum over labels of the absolute value of
this weight and of its first derivative in $\log e$ is
$\ll K\mathcal N_V(1+T)^C$ by the derivative estimate.
The condition on $b$ is independent of $e$. The bound for
the partial sums of $\mu(e)/e$ between any two such endpoints
is $O(\exp(-c\sqrt D))$ by the prime number theorem.
The other harmonic sums and the count of cells are
polynomial in $T$ with fixed exponents. Since
$\exp(-c\sqrt D)=T^{-c\sqrt B}$, this is sufficient
for \eqref{core23} on taking $B$ large enough.

In the last case $\log b>D/5$. If all primes of $b$ are
$\le P_*$, use \eqref{smoothnum23} again. Otherwise select
any $p>P_*$ in $b$ and put $b=p b_0$. This is an upper
bound argument, so we may count every such choice. Keep only
the condition $p\mid q_0$ among the restrictions from
$\rad b\mid q$, since $p>3$. For fixed $b_0,e,n_1,n_2$ and
$P\le p<2P$, the centers of the two polynomials vary by at
most $\log 2$ as $p$ varies. Whenever the cell has a term
in this prime interval their displacements at $p=P$ are
$O(1+C_9\log T)$ by \eqref{total23}. Use the supremum over
the translates, Cauchy--Schwarz and \eqref{mark23}. The sum
over the prime with weight $1/p$, including the sum over
labels of the absolute product, is
\[
                     \ll (1+K)\mathcal N_V P^{-1/10}.
\]
In fact $e^{2z}/V$ at each of these two base centers is a
fixed power of $T$ at most, with exponent depending on $C_9$.
Taking $C_*$ large enough gives $e^{2z}/V\le P^{5/4}$
and $P\ge (A+|t_i|)^{C_6}$ in each prime interval,
starting at $P_*$.
The sum over dyadic $P\ge P_*$ costs $O(P_*^{-1/10})$.
The remaining harmonic sums cost at most $O((1+D)^4)$ per
cell, and there are $O((1+D)^2)$ cells. This proves
\eqref{core23} by taking $C_*$ sufficiently large. No
estimate of the frequency of exceptional zeros was needed.

\subsection{Finishing the height estimate}
Insert \eqref{core23} in \eqref{twomaj} in the form verified
at \eqref{common23}. Summing the absolute majorants costs
\[
                 \ll (1+K) Y Z^\epsilon g(t) T^{-3}.
\]
After normalization by $Z^{1+\epsilon}g(t)G(r,t)$ this is
$O((1+K)T^{-2})$, since $e^{2r+\kappa|r|}$ is bounded for
 $r\le R_0$. The discarded part, the cost \eqref{paid23}
and the projection bounds are sufficient as well since
$G(r,t)\ge T^{-80}$. We have thus proved
\[
                     K^0\ll 1+o_{A\to\infty}(1)(1+K).
\]
Fix $B$ as above, choose $A$ large and use \eqref{rel23}
to obtain bounded
$K,J_*$ independently of $\epsilon$. Let $\epsilon$ tend
to zero. This proves Theorem~\ref{thm:ht23}, absorbing fixed
powers of the heights into the exponent in \eqref{pair23}.
\qed

\section{An estimate for unrestricted Gauss sums}\label{sec:raw22}

\subsection{The functional equation and local conventions}
For $c\equiv1\bmod3$ and $r\in\mathcal O\setminus\{0\}$ put
\[
 g_3(r,c)=\sum_{x\bmod c}\cub{x}{c}
          \exp(2\pi\ii\,\mathrm{Tr}_{K/\Q}(rx/c)),\qquad
 \Psi(r,s)=\sum_{c\equiv1\ (3)}\frac{g_3(r,c)}{(\N c)^s}.
\]
We identify primary elements with their ideals, and write
$\lambda_3=\sqrt{-3}$. We take $g(F)=g_3(1,F)$ and
$P(s)=(s-4/3)\zeta_K^{(3)}(3s-2)$.
We use the following facts.
\begin{enumerate}
\item The function $P(s)\Psi(r,s)$ is
holomorphic and of polynomial growth on each closed substrip of
$0<\real s<2$. On $\real s=1/2-\delta$ with $0<\delta<1/12$, for
$\ord_{\lambda_3}(r)\le4$ the product can be written as a bounded
number of terms of the form
\begin{equation}\label{PF}
   C(s,r)(\N r)^{1-s}\Psi(\lambda_3^j \upsilon r,2-s),
   \qquad 0\le j\le9,\quad\upsilon^6=1,
\end{equation}
with $|C(s,r)|\ll_\delta (2+|\imag s|)^C$ uniformly. More precisely,
when $r=\gamma a b$, for fixed $\gamma$ and rational $ab$ coprime
to $3$, the dependence of the coefficient on $ab$ may be taken to
be a character modulo $9$ of order dividing three.
\item The absolute value of $g_3(r,c)$ is multiplicative in $c$.
If $(u,c)=1$ then $g_3(ur,c)=\bar\psi_c(u)g_3(r,c)$ for rational
$u$. For a prime $\pi$ away from $3$ and $h\ge2$ one has
$|g_3(r,\pi^h)|\le(\N\pi)^h$. For $\ord_\pi r\le1$ a nonzero
value at $h\ge2$ requires $\ord_\pi r=1$ and $h=2$, in which case
its modulus is $(\N\pi)^{3/2}$. At $h=1$ the modulus is at most
$(\N\pi)^{1/2}$, with equality on units.
\end{enumerate}
For the first fact see Patterson~\cite[Proposition~5.1 and
Theorem~6.1]{Pat}, in the normalization of
\cite[(6.11)--(6.13)]{DDDS}. The gamma factors there are
$(2\pi)^{-2s}\Gamma(s-1/3)\Gamma(s-2/3)$. The pole at $2/3$
of the completed function is canceled on division by the gamma
factor. To verify the stated dependence, we may replace $ab$
by its primary associate without changing $\Psi$, since $-1$ is
a cube. The valuation and the unit in the decomposition at
$\lambda_3$ are then fixed. In Patterson's Proposition~5.1 the only
remaining dependence is through the reciprocal of the symbol
$\cub{\upsilon\lambda_3^j}{ab}$, with the primary associate
understood. By the supplementary laws for $\omega$ and $\lambda_3$
on rational primary arguments this is a character modulo $9$ of
order dividing three. In fact for a rational integer $n$ prime
to $3$ one has $\cub{\lambda_3}{(n)}=1$ by conjugation, since
$\bar\lambda_3=-\lambda_3$ and $-1$ is a cube. Also
$\cub{\omega}{(n)}=\omega^{(n^2-1)/3}$ by multiplication of the
local symbols. The unshifted coefficient in the functional
equation is independent of $ab$, since the additive character is
trivial on integral arguments. The second fact follows from
\cite[Lemmas~3.1 and~3.2]{DDDS}.

For later use we explain how a finite coprimality condition
on the modulus can be removed. Denote the series with
$(c,\pi)=1$ by $\Psi^{(\pi)}$, where $\pi$ is a primary
prime away from three. Additional omissions at other primes
may be imposed throughout. For $r$ a unit at $\pi$ put
$z=(\N\pi)^{-s}$, $g=g_3(r,\pi)$, $p_0=\N\pi$ and let
$A=\Psi^{(\pi)}(r,s)$, $B=\Psi^{(\pi)}(r\pi,s)$.
By \cite[(6.3)--(6.4)]{DDDS},
\begin{align}
   \Psi(r,s)=A+g z B,\qquad
   \Psi(r\pi,s)=B+p_0\bar g z^2 A .                      \label{restore}
\end{align}
The determinant is $1-p_0^2z^3$. To remove the omission
with an index $r\pi^2$ one may use the local formulas of
\cite[Corollary~6.2]{DDDS} or sum directly. Indeed the
terms with a factor of $\pi$ in the modulus have exponent
exactly three, by the local Gauss sum. Its value at $\pi^3$
is $-p_0^2$. Twisted multiplicativity thus gives
$\Psi(r\pi^2,s)=(1-p_0^2z^3)\Psi^{(\pi)}(r\pi^2,s)$.
This verifies the finite removal rule for all exponents
after reducing them modulo three in the restricted series.

\subsection{The estimate}
Return to the weights $h,k$ of \eqref{hclass}. Let $l$
be squarefree and prime to three, $L_0$ any positive
integer and $\delta$ a nonzero Eisenstein integer.
\begin{proposition}\label{prop:raw22}
For $X,M,N>0$, put $y=\N F/X$, $\Delta_0=1/32$.
We have
\begin{align}
 &\left|\sum_{\substack{(F,3)=1\\l^2\mid\N F,\ (\N F,L_0)=1}}
       \varpi_\tau(y)\sum_{m,n\ge1}
       \frac{\bar\xi(mn)g_3(\delta mn,F)}{\sqrt{mn\N F}}\,
       h\left(\frac{m}{M\sqrt y}\right)
       k\left(\frac{n}{N\sqrt y}\right)\right|          \notag\\
 &\quad\ll (l L_0\N\delta)^{C_0}
        X^{1-\Delta_0}(MN)^{\Delta_0}
        \exp(C\log^2(2+|\tau|)).                \label{raw22}
\end{align}
Here $C_0$ is absolute and the implied constant may depend
on the bounds in \eqref{hclass}.
\end{proposition}
This bound concerns $g_3(\delta mn,F)$, which need not
equal $g(F)\bar\psi_F(\delta mn)$ on these moduli.
In particular a squared prime in $F$ can give a nonzero
contribution.

\subsection{Translations of the weights}
We use some elementary properties of translates of $h$. Write
$H_0(z)=h(e^z)$ by Mellin inversion, so $H_0$ is entire.
For $-1/8\le\beta\le 9/8$ and any fixed nonnegative integer
$j$ there is a representation
\begin{align}
 e^{\beta x} H_0^{(j)}(x+\ii v)
       &=\int_\R B_{\beta,j}(u,v)e^{-(x-u)^2}\dd u ,
          \qquad x,v\in\R,                              \label{dec22}\\
 |B_{\beta,j}(u,v)|
       &\ll_j e^{v^2/2}\min(e^u,e^{-3u}). \notag
\end{align}
In the special case $\beta=0$, $v=0$, $j=0$ the function
$B(u)=B_{0,0}(u,0)$ extends to an entire function with
\begin{equation}\label{B22}
       |B(u+\ii v)|\ll e^{v^2/2}\min(e^u,e^{-3u}).
\end{equation}
Indeed the bilateral Laplace transform, with kernel $e^{zx}$,
of the density in \eqref{dec22} is
\[
 \pi^{-1/2}e^{-z^2/4}(-z-\beta)^j
              \wh h(z+\beta)e^{-\ii v(z+\beta)}.
\]
Invert on $\real z=-1$ or $3$. Gaussian integration costs
$O_j((1+|v|)^{C_j}e^{5v^2/13})$, which suffices for both formulas.
The same estimates with the same exponents in $u$ hold for any
fixed number of derivatives on the real axis. We can also use
any fixed constant in place of $3$.

\subsection{A block of moduli}
We first prove a bound on $U\le\N F<2U$, $U\ge1$. Let $D$
be a positive integer divisible by three. Let $\gamma$ be a
nonzero Eisenstein integer supported above $D$. Take characters
$\theta_i$ of order dividing three supported on the primes
of $D$, with modulus dividing $D^4$. In a double sum on
$(mn,D)=1$ use weights
\[
 f(e^x)=e^{(\beta+\ii t)x}\sum_{j=0}^1 z_j H_0^{(j)}(x+\ii v),
               \quad |z_j|\le1,\qquad \wh f(1/2)=0 ,
\]
where $\beta$ is in the range of \eqref{dec22}. Allow independent
parameters for the two weights $f_i$, using either $h$
or $k$ in the definition of $H_0$. Put
\[
      \mathcal W_i=\exp(C\log^2(2+|t_i|)+v_i^2/2).
\]
We claim that for arbitrary positive $M,N$,
\begin{align}
 &\sum_{U\le\N F<2U}
   \left|\sum_{\substack{m,n\ge1\\(mn,D)=1}}
     \frac{g_3(\gamma mn,F)\theta_1(m)\theta_2(n)}{\sqrt{mn\N F}}
                        f_1(m/M) f_2(n/N)\right|
             \ll D^C U\mathcal W_1\mathcal W_2 .           \label{block22}
\end{align}

First note a consequence of \eqref{dec22} and
Theorem~\ref{thm:ht23}. If $f$ is one of these weights then
the square norm over $\mathcal B_Z$ of
$P_{M/a}(\chi;f)$ is $\ll\sqrt Z\,\mathcal W_i$, uniformly
in $M$. Indeed use Minkowski, absorbing phases of modulus
one, and \eqref{height23} at frequency $-t_i$.
The same holds with $b$ in place of $a$ by interchanging
the two divisors. For the principal character of conductor one
and no labels the polynomial is $O(\mathcal W_i)$. For $M\ge1$
this follows from integral comparison using $\wh f(1/2)=0$,
since the integral of the absolute derivative of
$x^{-1/2} f(x/M)$ is $O(M^{-1/2}\mathcal W_i)$ by the bounds
following \eqref{dec22}. For $M<1$ use rapid decay.
Omitting primes of an extra integer $d$ costs at most
$\prod_{p\mid d}(1+p^{-1/2})$ in either estimate by
Möbius inversion.

Here are the local details for \eqref{block22}. Fix the part
$F_D$ above $D$. Its normalized Gauss sum costs at most
$(\N F_D)^{1/2}$. At the other primes use the following division.
\begin{itemize}
\item Keep in $F_s$ the split primes at which $F$ contains
one prime ideal to exponent one or two and no conjugate prime.
Their rational support has product $q_s$. For exponent one
$p\nmid mn$ is necessary. For exponent two we need
$\ord_p(mn)=1$ and the normalized Gauss sum costs $p^{1/2}$.
Write $a,b$ for the products of the latter primes assigned to
$m,n$ respectively. The factor $(ab)^{-1/2}$ in the weight
cancels this cost, and $\N F_s=q_s ab$.
\item Put the remaining part outside $D$ in $F_r$.
For $p\mid\N F_r$, put $L_p=\ord_p\N F_r$ and let $h_p$
be the largest ideal exponent above $p$. If $h_p=1$, then
$L_p=2$, $p\nmid mn$ and the normalized Gauss sum costs one.
If $h_p\ge2$, then $j_p=\ord_p(mn)\ge h_p-1$ and the cost
is at most $p^{L_p/2}$. For $h_p=2$ the case of exponents
two and one cannot occur, so $L_p\ge4$.
\end{itemize}
These restrictions follow from the local Gauss sums cited at
\eqref{PF}. In particular the lower bound on $j_p$ follows by
summing over the shifts by a uniformizer to the power $h_p-1$
in the corresponding local ring. Split off the powers of
$p\mid\N F_r$ from $m,n$ in any of the $j_p+1$ ways.
Writing the remaining variables as $m',n'$, the Gauss sum
depends on their product by $\bar\psi_F(m'n')$.
Here $m'n'$ is prime to the extracted primes, and at the
single primes of exponent one the character gives the required
zero. The factors $\theta_i$ on the removed parts are bounded
in modulus by one.

For fixed $F_D,F_r$ and the powers removed there, the two
polynomials thus obtained have lengths $M'/a,N'/b$ for fixed
$M',N'$. Their characters are $\bar\psi_{F_s}$ times fixed
characters at the extracted primes, with the possible extra
omissions there. Each fixed primitive factor can be incorporated
in the corresponding label by multiplying the underlying
primitive character by that factor. Away from three the new
primitive conductor is $q_s d_i$ with $d_i\ll D^4\rad(\N F_r)$
independent of $F_s$. The two labels for a given polynomial are
still $a,b$, and this map of labels is injective, since $q_s$
is coprime to the fixed factors. The part at three is one of
the three allowed characters. The norm scale is now
$d_i U/\N(F_D F_r)$ up to a fixed factor. A possible conductor
with prime-to-three part one is handled by the individual
principal estimate above or by the same integral comparison for
a nonprincipal character modulo nine, using bounded partial sums.
In this case $q_s=a=b=1$ and $U/\N(F_D F_r)>1/2$.
Thus Cauchy--Schwarz and the square norm estimates give
\[
 \ll D^C \mathcal W_1\mathcal W_2\,\frac{U}{\N(F_D F_r)}
       \prod_{p\mid\N F_r}(Cp)
\]
before the local costs. The assignments of the primes of
exponent two in $F_s$ are already counted by the two labels,
including their possible interchange. In particular there is
no factor $2^{\omega(ab)}$ here.

At the primes of $D$ the sum over $F_D$ now costs
$\prod_{\fp\mid D}(1-(\N\fp)^{-1/2})^{-1}\ll D^C$.
For the part $F_r$ one can improve the last product in the
display by replacing $Cp$ by $C$ at $h_p=1$, since the
character on rational units is then trivial. In fact a factor
$p$ for the primitive conductor is needed only where
$\psi_{F_r}$ is nonprincipal locally. Thus at $h_p=1$ the
local cost is $O(p^{-2})$. At $h_p\ge2$ it is at most
\begin{equation}\label{rcost22}
        C(j_p+1)p^{1-L_p/2-j_p/2}.
\end{equation}
For $h_p=2$ this is summable since $L_p\ge4$. For
$h_p\ge3$ use $L_p\ge h_p$, $j_p\ge h_p-1$.
After summing all exponents the cost for a nonempty part at $p$
is $O(p^{-3/2})$. This proves \eqref{block22}, and proves also
that we may insert $(\rad\N F_r)^{1/8}$ in the majorant.

\subsection{Moving the Gauss series without a logarithmic loss}
For $\ord_{\lambda_3}\gamma\le 4$ put
\[
    f_1(e^x)=h(e^{x+\ii v_1}),\qquad
    f_2(e^x)=k(e^{x+\ii v_2}),
\]
\[
 \mathcal Z(s)=P(s)
 \sum_{\substack{m,n\ge1\\(mn,D)=1}}
  \frac{\theta_1(m)\theta_2(n)}{\sqrt{mn}}
          f_1(m/M) f_2(n/N)\Psi(\gamma mn,s).
\]
Here the other data are as in \eqref{block22}. Put
$s=3/2-\Delta_0+\ii\tau$, $Y=MN$. We claim
\begin{equation}\label{z22}
 |\mathcal Z(s)|\ll
 (D\N\gamma)^C\exp\big(C\log^2(2+|\tau|)+
                  (v_1^2+v_2^2)/2\big)Y^{\Delta_0}.
\end{equation}
The exponent on $Y$ has no additional $\epsilon$.
For the integration variable $w$ use the operator
\[
 \mathscr D_w f(x)=-x f'(x)+(2w-5/2)f(x),\qquad
 \wh{\mathscr D_w f}(z)=(z+2w-5/2)\wh f(z).
\]
Replace each $f_i$ in $\mathcal Z(w)$ by $\mathscr D_w f_i$,
and denote the result by $\mathcal Z_1(w)$. Move the line of
\[
 \avint{3/2+\Delta_0}
          \mathcal Z_1(w)e^{(w-s)^2}Y^{w-s}\frac{\dd w}{w-s}
\]
to $1/2-\Delta_0$. The only residue is $\mathcal Z_1(s)$ by
the holomorphy stated before \eqref{PF}. The growth bounds
there and Mellin inversion for the $f_i$ justify this shift.
On the right expand $\Psi$ and group the moduli by dyadic
norm $U$. On the left first use \eqref{PF} and then expand
the series at $2-w$ in the same way. The two weights there,
after removing $(\N\gamma)^{1-w}Y^{2(1-w)}$, are
\[
                    x^{2(1-w)}\mathscr D_w f_i(x).
\]
Their Mellin transforms vanish at $1/2$, since the multiplier
$z+2w-5/2$ vanishes at $z=1/2+2(1-w)$. The right weights
retain their original zero. By \eqref{PF} the possible extra
characters on $mn$ have modulus nine and are allowed in
\eqref{block22}. The finite coefficients after reflection are
holomorphic with polynomial growth throughout
$|\real w-1/2|\le\Delta_0$ as follows directly from
\cite[(6.11)--(6.12)]{DDDS}. In particular $1-3^{3w-4}$ does
not vanish there, the gamma quotient has polynomial growth and
$\zeta_K^{(3)}(4-3w)$ is absolutely convergent. The dependence
on the fixed $\gamma$ is harmless.

For each $U\le Y$ move the right integral to $3/2-\Delta_0/2$
and the left integral to $1/2+\Delta_0$. The finite blocks
are holomorphic in the respective strips and no pole of
$(w-s)^{-1}$ is crossed. The right prefactor $P(w)$ has no pole
in that strip. For $U>Y$ retain the two original lines.
With $\sigma=\real w$, the factors of $Y,U$ given by
\eqref{block22} are respectively
\[
 Y^{\Delta_0}(Y/U)^{\sigma-3/2},
 \qquad
 Y^{\Delta_0}(U/Y)^{\sigma-1/2}.
\]
Their sums are $O(Y^{\Delta_0})$, including $Y<1$.
The $t_i$ in \eqref{block22} on the left equal $-2\imag w$.
The height cost
$\exp(C\log^2(2+|\imag w|))$ and fixed polynomial
factors from the derivatives are absorbed by the Gaussian
in $w-s$ and $\exp(C\log^2(2+|\tau|))$.
This proves \eqref{z22} with both operators at $s$. Now use
\[
      f_i(x)=\int_0^1 u^{2s-5/2}(\mathscr D_s f_i)(x/u)\frac{\dd u}u
\]
by integration of a derivative. This decreases the two scales by
independent factors in $(0,1]$, and the integrals after using
the bound converge since $2\real s-5/2>0$. This proves \eqref{z22}.

\subsection{The fixed divisibility condition}
We finish the proof of Proposition~\ref{prop:raw22}.
Put $D=3l\,\rad(L_0\N\delta)$, increasing it by a fixed factor
if necessary. Mellin inversion in $y$ on
$\real s=3/2+\Delta_0$ introduces the factors
\begin{equation}\label{logmell22}
 X^{s-1/2}
 \int_\R e^{-v^2+(s-1/2+\ii\tau)v}
       h(e^{-v/2}m/M)k(e^{-v/2}n/N)\dd v .
\end{equation}
The conductor denominator is now $(\N F)^s$.
All operations on this line follow by absolute convergence.
Indeed, for fixed $\delta mn$ the local Gauss bound gives
absolute convergence with at most polynomial dependence on $mn$.

Separate $F=F_1 F_2$, with $F_1$ supported above $D$ and
$(F_2,D)=1$. All imposed restrictions on $F$ concern $F_1$.
Write $m=m_1m'$, $n=n_1n'$ with $m_1,n_1$ supported on
primes of $D$ and $(m'n',D)=1$. Twisted multiplicativity gives
\[
 g_3(\delta mn,F)=g_3(\delta m_1n_1,F_1)\bar\psi_{F_1}(m'n')\,
        g_3(\delta m_1n_1 F_1 m'n',F_2),
\]
using the primary generator of $F_1$. In the last index
$\delta m_1n_1 F_1$ reduce exponents at all primes above $D$
modulo three, since $F_2$ is coprime to them. Remove the
restriction $(F_2,D)=1$ by \cite[Corollary~6.2]{DDDS}, at the
primes above $D$ away from three only, as in \eqref{restore}.
This produces at most $D^C$ raw series $\Psi(\gamma m'n',s)$.
We record explicitly the uniformity here. The extra factors in
the index are divisors or inverse divisors of the product of
the prime ideals in question, as in \eqref{restore}, and the
final index is integral. Thus $\N\gamma\le D^C$ and
$\ord_{\lambda_3}\gamma\le2$. The finite denominators are
bounded on $\real s\ge3/2-\Delta_0$, and the finite Gauss
sums have polynomial cost in $D$. Their dependence on $m'n'$
is a character supported on $D$, with conductor dividing
$D^4$, since the free variables are units at these primes.
The same holds for the factor $\bar\psi_{F_1}$ on these units.
This proves the claimed reduction with no power of $\N F_1$
beyond the initial bound $|g_3(\delta m_1n_1,F_1)|\le\N F_1$.

Move to $\real s=3/2-\Delta_0$, which is to the right of $4/3$.
Here $1/P(s)$ is bounded. For fixed $s$ in the strip we may
translate the $v$-line in \eqref{logmell22} to
$\imag v=(\imag s+\tau)/5$. The two translated arguments have
imaginary part $-(\imag s+\tau)/10$ in logarithmic coordinates,
and their positive scales are now
$M e^{\real v/2}/m_1,N e^{\real v/2}/n_1$.
The shift is legitimate by \eqref{dec22}. On the new line
\eqref{z22} applies. The height exponent from
\eqref{logmell22} and \eqref{z22} is at most
\[
      -\tfrac3{20}(\imag s+\tau)^2+C\log^2(2+|\imag s|) .
\]
The integral costs at most $O(\exp(C\log^2(2+|\tau|)))$
in this variable.
The integral over $\real v$ is bounded after removing
$(MN/(m_1n_1))^{\Delta_0}$. The sums of the remaining local
majorants are bounded by a power of $D$, since the $F_1$ sum
uses $(\N F_1)^{-1/2+\Delta_0}$ and the $m_1,n_1$ sums use
at least the inverse square root. These arguments justify the
moves by first fixing $F_1,m_1,n_1$. On horizontal segments
one can use the polynomial bound before \eqref{PF} at fixed
scales and the same $v$-translation. Summing the resulting
identities is justified by the bounds on the two vertical lines.
This proves \eqref{raw22}.

\section{A divisor cutoff depending on the length}\label{sec:sieve}

We prove \eqref{E23} in two steps. This section establishes
the required estimates over all ideals with a finite divisor
sum. Section~\ref{sec:extra} bounds the extra terms on ideals
whose rational norm has a square factor. Fix one of the
allowed $\xi$ and let $\epsilon_\xi$ be its ordinary root
number, with $\epsilon_\xi=1$ for the character identically
one. For $F$ prime to three set
\[
 q_F=c_\xi\N F,\quad y_F=q_F/Q,\quad
 \chi_F=\xi\psi_F,\qquad d(F)=\prod_{p^2\mid\N F}p .
\]
The parameter is called good when $d(F)=1$.
For these parameters $q_F$ is the actual conductor of $\chi_F$.
The unit ideal when $\xi$ is identically one is omitted from
the primitive sum, and its contribution at frequency $\tau$
is negligible by $W(1/Q)$.

\subsection{Root numbers and the two extended expressions}
For a good $F$ the identity $g(F)=\tau(\psi_F)$ follows from
\cite[(10)--(13)]{BY}. Indeed for a primary generator
$a$ we may use integers as representatives modulo $a$,
and the trace multiplies the additive numerator by
$a+\bar a$ modulo $\N F$. The symbol of $a+\bar a$
modulo $a$ is one since by cubic reciprocity
$\cub{\bar a}{a}=\cub{a}{\bar a}$ and the two are conjugate.
For $c_\xi=9$ the root number is
\[
       \epsilon_{\xi\psi_F}
            =\epsilon_\xi\,\frac{g(F)}{\sqrt{\N F}}\,
                    \xi(\N F)\psi_F(9) .
\]
There is a fixed unit $\upsilon=\omega^{\pm1}$ such that
$\xi(\N F)=\overline{\cub{\upsilon}{F}}$, since
$\cub{\omega}{F}=\omega^{(\N F-1)/3}$ by multiplication of
the local symbols and $\xi$ is nontrivial on $\{1,4,7\}$
modulo nine. Put $\delta_\xi=3\upsilon$ in this case,
and $\delta_\xi=1$ for $c_\xi=1$. Thus for all good $F$
and all $m,n$,
\begin{align}
       \epsilon_{\chi_F}\bar\chi_F(mn)
         =\epsilon_\xi\bar\xi(mn)
                     \frac{g_3(\delta_\xi mn,F)}{\sqrt{\N F}} .
                                                          \label{root24}
\end{align}
At a prime of $F$ dividing $mn$ both sides vanish, by
the prime Gauss sum.

Choose a sufficiently small absolute $\nu_0>0$, to be
specified by the estimates below. For $0\le D\le\cL$ put
\begin{align}
 \lambda_D(F)&=\sum_{\substack{w\mid d(F)\\
                                  w\le\exp(\nu_0D)}}\mu(w),\notag\\
 U_{F,t}(D;h)&=\lambda_D(F)
           P_{\sqrt{q_F}e^{-D}/t}(\chi_F;h),\qquad t\ge1 .
                                                        \label{U24}
\end{align}
The cutoff is applied to each polynomial separately.
We use the following two extensions of the summands, before
the factors $\varpi_\tau(y_F)\chi_F(H)$ are inserted.
\begin{align}
 \mathscr A_F&=U_{F,1}(D;h)\cl{U_{F,1}(D';\bar k)},\notag\\
 \mathscr B_F&=\epsilon_\xi\lambda_D(F)\lambda_{D'}(F)
    \sum_{m,n\ge1}\frac{\bar\xi(mn)g_3(\delta_\xi mn,F)}
                                      {\sqrt{mn\N F}}\,
                  h_D(m;q_F)k_{D'}(n;q_F).               \label{AB24}
\end{align}
By \eqref{root24} these agree on the good parameters
with the terms of \eqref{Ak24} and \eqref{Bk24}.
All ideals prime to three are now included.

Expand the two divisor sums. Their joint condition is
$l^2\mid\N F$, $l=[w,w']$ the least common multiple.
For $\mathscr B_F$ the twist costs a scalar $\xi(H)$
and the restriction $(\N F,H)=1$. Indeed on that
restriction the shift identity replaces $\delta_\xi$ by
$\delta_\xi H^2$. Apply Proposition~\ref{prop:raw22} with
$X=Q/c_\xi$, $M=\sqrt Q e^{-D}$, $N=\sqrt Q e^{-D'}$
and $L_0=H$. Using $H\le R^3$, the cost for each term is
\[
        \ll (Rl)^C Q\exp(C\log^2(2+|\tau|)
                                          -\Delta_0(D+D')) .
\]
Since $l\le ww'$, the two sums lose at most
$O(\exp((C+1)\nu_0(D+D')))$, with $C$ absolute.
Choose $\nu_0$ sufficiently small. This proves the bound
of \eqref{E23} for the extended root number sum.

\subsection{Two lengths moving with the conductor}

For the ordinary expression we use \eqref{twoaux} with
a moving length. To avoid confusion with the frequency
in the polynomials there, take that frequency zero.
Write $v=\log(a^2\N E/X)$ and use in \eqref{twoT} the
two weights $h,k$ at lengths $e^{x+v/2}/a,e^{y+v/2}/a$,
respectively, with characters $\chi_E,\bar\chi_E$.
Use the test $\varpi_\tau(e^v)$ on the conductor. By
\eqref{dec22} and \eqref{B22} this amounts to integrating
the two Gaussian packets at centers
$x+b-\log a$ and $y+b'-\log a$ against the conductor test
\[
    e^{-v^2+\ii\tau v}\,B_h(b-v/2)B_k(b'-v/2)
\]
and then integrating in $b,b'$. Here $B_h,B_k$ denote
the two densities in \eqref{B22}. For any fixed strip
the Mellin transform of this test at $s$ is
\begin{equation}\label{mov24}
   \ll M(b)M(b')e^{-(\imag s+\tau)^2/10},
                 \qquad M(b)=\min(e^b,e^{-3b}).
\end{equation}
Shift the $v$-line up by $\ii(\imag s+\tau)/4$,
use \eqref{B22} and $M(b-u)\le M(b)e^{3|u|}$.
The quadratic exponent in $\imag s+\tau$ is bounded by
$1/16-1/4+1/64<-1/10$.

The proof of \eqref{twoaux} applies directly to this test.
For the principal projection use the same lines $1/4,2$
as before, at cost polynomial in $1+|\tau|$ apart from
$M(b)M(b')$. In the nonprincipal terms put $u=\imag v$
in the notation of \eqref{gammareflect}, so the two new
heights are $-2u$. Since the transform is evaluated at
$1-v$, \eqref{mov24} gives $M(b)M(b')e^{-(u-\tau)^2/10}$
in place of $e^{-u^2/4}$ in \eqref{twofactor}. Now use
\eqref{pair23} directly at scale $V$. The factor
$e^{-u^2/5}g(\tau)$ in \eqref{twomaj} is thus replaced by
$M(b)M(b')\exp(C\log^2(2+|u|)-(u-\tau)^2/10)$, taking
$\epsilon=0$. The height integral satisfies
\[
      \int_\R(1+|u|)^C
       e^{C\log^2(2+|u|)-(u-\tau)^2/10}\dd u
                        \ll e^{C'\log^2(2+|\tau|)}.
\]
The summation over the arithmetic variables is unchanged.
The factors $M(b)e^{\alpha b}$ with $0\le\alpha\le1$
are integrable with all fixed polynomial moments.
It follows that \eqref{twoaux} at polynomial frequency zero
holds for the moving weights, with $\epsilon=0$,
$J_* g(0)$ replaced by a fixed constant and the extra
factor $\exp(C\log^2(2+|\tau|))$ on the entire
error. The residue now uses integration in $y_0=a^2\N E/X$
against $\varpi_\tau(y_0)\dd y_0$ with the two lengths
multiplied by $\sqrt{y_0}$. Its bounds \eqref{twocube}
hold as before, since their absolute estimates are uniform
under a common translation of the centers.

\subsection{The ordinary sum and the completed residues}
In $\mathscr A_F$ impose $l^2\mid\N F$ by an ideal expansion.
For $p\mid l$ let $\beta_p(F)=\one_{p^2\mid\N F}$. At an
inert prime this means $(p)\mid F$. At a split prime with
ideals $\pi,\bar\pi$, using brackets for divisibility by
the enclosed ideal,
\begin{equation}\label{bad}
 \beta_p=[\pi^2]+[\pi\bar\pi]+[\bar\pi^2]
                   -[\pi^2\bar\pi]-[\pi\bar\pi^2].
\end{equation}
Thus each term is $F=I_2 E$ with
$l^2\le\N I_2\le l^3$, and there are at most $5^{\omega(l)}$
terms with signs. In the moving weight estimate set
\begin{align*}
  a&=1,\quad \vartheta=\psi_{I_2},\quad m_0=\rad(\N I_2),
                    \quad X=Q/(c_\xi\N I_2),\\
  x&=\tfrac12\log Q-D,\qquad y=\tfrac12\log Q-D'.
\end{align*}
When $(m_0,H)>1$ the term is zero. We have $X\ge1$ for
large $Q$ since $D,D'\le\cL$ and $\nu_0$ is small.
The error, before summing in $w,w'$, is
\[
    \ll (Rl)^C Q
           \exp(C\log^2(2+|\tau|)-c(D+D')) .
\]
This uses $\mathcal H\ll A+1+\log H+D+D'$ and absorbs
fixed polynomial factors by a small decrease of $c$.
As before, take $\nu_0$ sufficiently small to retain the
exponential saving in $D+D'$.

For the residues complete the two sums over $w,w'$.
Each squarefree $l$ is the least common multiple of at
most $3^{\omega(l)}$ pairs of divisors. The omitted terms
have $l>\exp(\nu_0\min(D,D'))$. By \eqref{twocube}
they therefore cost at most
\begin{align*}
  &\ll Q R^C e^{-c_1|D-D'|}
         \sum_{l>\exp(\nu_0\min(D,D'))}\frac{15^{\omega(l)}}{l^2}\\
  &\ll Q R^C e^{-c_1|D-D'|-\nu_0\min(D,D')/2} .
\end{align*}
These residues are defined by the explicit formula even for
$X<1$. The two exponential savings together give the
required decay in $D+D'$. At a cube $k_0'=Hmn^2$,
the complete local product imposes squarefree rational
norm since $(1-\beta_p)^2=1-\beta_p$. In the family
prime to three the residue is consequently the residue
of the Euler product
\[
       \prod_{\substack{p\equiv1\ (3)\\p\nmid k_0'}}
                              (1+2p^{-s}),
\]
equal to $\rho c(k_0')$ by \eqref{density} on extracting
$\zeta_K^{(3)}(s)$. The two other choices of $\xi$ each
give a factor $\one_{3\nmid k_0'}/9$ relative to this one.
This proves that the completed residue is precisely
\eqref{Cdd22}. We have proved \eqref{E23} on the extended
family.

\section{The terms with a square in the norm}\label{sec:extra}

\subsection{A prime in the second divisor}
We first deduce a consequence of \eqref{mark23}, now with
bounded $K$ and $\epsilon\to0$. If $P\ge1$, $M^2\le C Z$,
and $r(b)$ counts the prime divisors of $b$ in $[P,2P)$, then
\begin{align}
      \sum_{\substack{\mathcal B_Z\\a=1,\ r(b)>0}}
           \sup_{1/2\le u\le2}|P_{uM}(\chi;h)|^2
                        &\ll Z P^{-1/10}.               \label{primegain22}
\end{align}
Use \eqref{dec22} with $\beta=v=j=0$. For the Gaussian
with center $z=\log M+k$, take first $k\le(\log P)/16$
and $P$ large. Delete one of the indicated primes from
$b$, leaving $q_0$ unchanged. The new scales are $V\asymp Z/P$
and the multiplicity is at most $N_P(q_0)$. We have
$e^{2z}\ll ZP^{1/8}\le VP^{5/4}$ for large $P$, allowing
for fixed constants. Use \eqref{mark23} at $t=0$ and sum
over the bounded number of scales, at cost
$O((Z/P)P^{9/10})$. For greater $k$ keep the original labels
and use \eqref{height23} with \eqref{ent24}. By Minkowski
this portion costs at most
$O(Z(\int_{(\log P)/16}^\infty e^{-3k}\dd k)^2)$
in the sum of squares. Bounded $P$ follows directly from
the unrestricted estimate. This proves \eqref{primegain22}.

\subsection{An estimate for either divisor}
Write $F=F_sF_r$ as in \eqref{block22} with the exceptional
integer there equal to three. In particular, $F_s$ has
just one prime ideal of exponent one or two above each of
its rational primes, and $(\N F_s,\N F_r)=1$. Write
\[
 R'=\rad(\N F_r),\qquad R_1=\operatorname{cond}(\psi_{F_r}),
       \qquad w_s=\prod_{\ord_p\N F_s=2}p .
\]
Here the conductor is that of the inducing primitive
Dirichlet character. Thus $R_1\mid R'$ and $p\nmid R_1$
for $h_p=1$ in the notation of \eqref{rcost22}.
We have $d(F)=R'w_s$.

For every fixed $F_r$, uniformly in $t\ge1$ and $0\le D\le\cL$,
we claim
\begin{align}
 \sum_{\substack{F_s\\d(F)>1}} W(y_F)
      \sum_{ab=w_s}|U_{F,at}(D;h)|^2
  &\ll \frac{Q}{\N F_r}\,
         C^{\omega(R')} R_1 (\N F_r)^{1/32}e^{-cD}.
                                                     \label{marked22}
\end{align}
Choose a small $\nu_1>0$ and then $\nu_0$ small enough
in terms of $\nu_1$ and all earlier requirements.

If $\N F_r>e^{\nu_1D}$ use
$|\lambda_D|\le e^{\nu_0 D}$ and the argument of
\eqref{block22}. For $\N F_s\asymp Z$ the scale in
\eqref{height23} after inserting the primitive character
from $F_r$ is $ZR_1$. The length is
$\sqrt{c_\xi Z\N F_r}\,e^{-D}/(at)$ up to a bounded ratio.
Take the supremum over the ratio using \eqref{ent24} and
\eqref{dec22}. A possible unit parameter and the extra
omissions at primes of $R'$ are treated as in \eqref{block22}.
Before $W$ and $|\lambda_D|^2$ the cost is at most
$O(ZC^{\omega(R')}R_1)$. Use
\begin{equation}\label{sumW24}
 \sum_{Z=1,2,4,\ldots} Z
      \sup_{u\in[Z,2Z]}W(c_\xi u\N F_r/Q)\ll Q/\N F_r
\end{equation}
and absorb $e^{2\nu_0D}$ in $(\N F_r)^{1/32}e^{-cD}$.

Assume henceforth $\N F_r\le e^{\nu_1D}$, put $P_0=e^{\nu_0D}$
and take first $R'a>1$. If $R'a\le P_0^{1/2}$, a nonzero
$\lambda_D$ requires a divisor of $b$ in $(P_0^{1/2},P_0]$.
Indeed group the sum by its divisor of $b$. Below that
interval the full sum of $\mu$ over the divisors of $R'a$
occurs and is zero. Also, grouping pairs of divisors by
their least common multiple gives
\[
 |\lambda_D|^2\le\sum_{\substack{w\mid R'ab\\w\le P_0^2}}
                                     3^{\omega(w)}.
\]
It follows that for $R'a>1$ we have
\begin{equation}\label{lambdabound22}
 |\lambda_D|^2\le C^{\omega(R')}
   \sum_{\substack{u\mid a,\ u\le P_0^2\\
                   v\mid b,\ v\le P_0^3\\
                   \max(R'a,v)>P_0^{1/2}}} C^{\omega(uv)} .
\end{equation}
In the small $R'a$ case take the least common multiple of
the required divisor and the part of $w$ in $b$. All choices
and weights cost at most a fixed constant per prime.

For fixed $u,v$ remove the primes of $v$ from $F_s$,
fixing their orientations in at most $2^{\omega(v)}$ ways.
The removed norm is $v^2$ and $a$ stays unchanged. Apply
\eqref{twoparam} to the remaining part with labels $a,b/v$
and enlarge by positivity. In the moving version of
\eqref{twoaux} and \eqref{twocube} take
\[
 X=\frac{Q}{c_\xi(\N F_r)v^2},\qquad m_0=R'v,\qquad H=1,
 \qquad x=y=\tfrac12\log Q-D-\log t .
\]
Use $\tau=0$, weights $h,\bar h$ and $\vartheta$ the
character on the fixed parts, including $F_r$. Restrict $I$
in \eqref{twoT} by $u\mid a$, $(a,R'v)=1$ and the condition
on $\max(R'a,v)$. If the remaining parameter equals the unit
it is included in the enlargement. We have $X\ge1$ for large
$Q$ since $\nu_1+6\nu_0<1$ and $D\le\cL$.

The error \eqref{twoaux}, summed over $u,v$ with the above
weights and choices, is
\[
   \ll \frac Q{\N F_r}\exp(-D/2+C'(\nu_0+\nu_1)D).
\]
Indeed $\sqrt{XY}$ and $Y$ each save at least $e^{-D}/t$
relative to $Q$, $\mathcal H\ll 1+D+\log t$, and
the other factors cost at most $C\exp(C'(\nu_0+\nu_1)D)$
after summation. Take $\nu_1,\nu_0$ sufficiently small.
For the residues keep the sum over $a$ in \eqref{twocube}.
Summing first over $u\mid a$ gives the bound
\[
   \ll\frac{Q C^{\omega(R')}}{\N F_r}
      \sum_{\substack{a,v\ge1\\\max(R'a,v)>P_0^{1/2}}}
                          \frac{C'^{\,\omega(av)}}{a^2v^2}.
\]
Insert $(R'av)^{1/32}P_0^{-1/64}$, which proves
\eqref{marked22} in this case. This calculation also applies
to $R'=a=1$ when the weight is replaced by
$\sum_{v\mid b,\,P_0^{1/64}<v\le P_0^3}C^{\omega(v)}$.
Use $v^{1/32}P_0^{-1/2048}$ in the residue bound.

It remains to consider $R'=a=1$, $b>1$. For nonzero
$\lambda_D$ we have $b>P_0$. If a divisor in
$(P_0^{1/2},P_0]$ exists, the least common multiple
argument of \eqref{lambdabound22} and the last calculation
apply. Otherwise some prime of $b$ exceeds $P_0^{1/2}$.
Indeed if all were smaller, multiply primes successively
until the product first exceeds $P_0^{1/2}$. In the
majorant $\sum_{v\mid b,\,v\le P_0^2}3^{\omega(v)}$ for
$|\lambda_D|^2$, the part with $v>P_0^{1/64}$ was already
treated. The remaining weight is
$\ll P_0^{1/64}(1+\log P_0)^C$ by harmonic summation.
On $Z\le\N F_s<2Z$ apply \eqref{primegain22} with
$M=\sqrt{c_\xi Z}e^{-D}/t$ and sum over dyadic
$P\gg P_0^{1/2}$. The cost is $O(Z P_0^{-1/20})$ before
the weight. Since $1/64<1/20$, \eqref{sumW24} now proves
\eqref{marked22}.

\subsection{Subtracting the extra terms}
For the ordinary product in \eqref{AB24} use Cauchy--Schwarz
and \eqref{marked22} at $a=1$ for both polynomials.
The sum of $C^{\omega(R')}R_1(\N F_r)^{-31/32}$ converges.
For $L_p=2$ the primitive part at $p$ is trivial, and
for $L_p\ge3$ the extra cost is at most $p$.

In the other product remove from $mn$ the indicated powers
at the primes of $F_r$ as in \eqref{block22}, with valuations
$j_p$ and assignments $t_1t_2=\prod_{p\mid R'}p^{j_p}$.
The primes of exponent two in $F_s$ give $ab=w_s$.
The absolute values of the resulting terms are bounded by
\[
 |U_{F,a t_1}(D;\bar h)\,U_{F,b t_2}(D';\bar k)|
             \prod_{\substack{p\mid R'\\ h_p\ge2}}
                                   p^{(L_p-j_p)/2}.
\]
This uses \eqref{U24}, since the remaining dependence
of the Gauss sum on the free variables is precisely
$\bar\psi_F(m'n')$, including its zeros. Apply
Cauchy--Schwarz and \eqref{marked22} to both polynomials,
interchanging $a,b$ in the second. Sum over $F_r$ and
the assignments using \eqref{rcost22} with the additional
factor $p^{L_p/32}$. The sum still converges, since for
$h_p=1$ the old cost was $O(p^{-2})$, for $h_p=2$ we have
$L_p\ge4,\ j_p\ge1$, and for $h_p\ge3$ we have
$L_p\ge h_p,\ j_p\ge h_p-1$. This includes $F_r=(1)$
and $w_s>1$. Thus
\[
   \sum_{d(F)>1} W(y_F)
       \big(|\mathscr A_F|+|\mathscr B_F|\big)
                   \ll Q e^{-c(D+D')} .
\]
The twist and the frequency on the conductor cost at most
one in absolute value. This finishes the proof of \eqref{E23}.

\section{Endpoint estimates}\label{sec:sharp}

Let $I$ be any interval in $[-\log 2,\log 2]$, possibly
a singleton, and $f(e^v)=\one_I(v)$. Define
\[
 P(v)=c_0(\sin v/v)^8,\qquad
 H_0(v)=\int_{|v|}^\infty u(\sin u/u)^6\dd u ,
\]
where $\int_\R P=1$ and the ratios are one at zero.
The functions are nonnegative, with Fourier transforms
supported in $[-8,8]$. For $H_0$ this follows by taking the
derivative $-v(\sin v/v)^6$ and using integrability of $H_0$.
Also $H_0$ decreases with $|v|$ and $H_0(v)\asymp(1+|v|)^{-4}$
by integrating over periods. For $T\ge1$ put
\begin{align*}
 \phi_T(e^v)&= e^{-v^2}
        \big((e^{(\cdot)^2}\one_I)*(T P(T\,\cdot))\big)(v),
   &H_T(e^v)&=e^{-v^2}\left(T^{-1}
               +\sum_{v_0\in\partial I} H_0(T(v-v_0))\right).
\end{align*}
Here the subscript $T$ on $\phi$ denotes an approximant,
distinct from the frequency notation $\varpi_\tau$ above.
We have
\begin{align}
 |\phi_T-f|&\le C H_T,\qquad
       0\le H_T\ll W,\qquad \wh H_T(1)\ll1/T.             \label{appro22}
\end{align}
Indeed the Lipschitz error inside the interval is $O(1/T)$,
and the tails at an endpoint cost $O((1+T|v-v_0|)^{-7})$.
In particular the inequality holds for either choice at an
endpoint, including a singleton. Dividing
each of the two approximants by $W$ gives a Fourier integral
supported on $|\tau|\le8T$ with total variation $O(1+\log T)$.
This follows for the first from the $O((1+|\tau|)^{-1})$
bound on the transform of $e^{v^2}\one_I(v)$, and for the
second from scaling, including a point mass at frequency zero.

Take $U=1+D+D'$ and $T=\exp(\alpha\sqrt U)$ with a
sufficiently small fixed $\alpha>0$. In \eqref{E23}
the frequency cost up to $8T$ is $O(\exp(2 C\alpha^2 U))$.
Hence integration against
the Fourier measures gives
\begin{align*}
 |\mathcal A_H(D,D';\phi_T)-\mathcal C_H(D,D';\phi_T)|
       +|\mathcal B_H(D,D';\phi_T)|\ll Qe^{-cU}
\end{align*}
whenever $U\ge C_1 J$ with $C_1$ sufficiently large.
Replacing $\phi_T$ by $f$ in the cube integral costs
$O(Q/T)$ by \eqref{cube24}.

Of the two lengths, one has parameter
$D_0=\max(D,D')\ge(U-1)/2$. For that polynomial use
\eqref{E23} at $H=1$, twice with parameter $D_0$ in
the ordinary product, with conjugate weights. Integrating
against the Fourier measure for $H_T/W$ gives
\[
 \sum_\chi^* H_T(q/Q)|P_{D_0}^\circ(\chi;h)|^2
                       \ll Q(T^{-1}+e^{-cU})
\]
by \eqref{cube24} and \eqref{appro22}. The weight $h$
can equally be $k$ and conjugation permutes the characters.
For the other polynomial, $H_T\ll W$ and the same
ordinary estimate at $\tau=0$ give $O(Q)$. Apply
Cauchy--Schwarz and \eqref{appro22} to change the test
in either correlation. The cost is $O(Q e^{-c\sqrt U})$.
This proves \eqref{kernelsharp24}. For $W$ it follows
immediately from \eqref{E23}. The proof of
Proposition~\ref{prop:kernel} is complete.

\section{Isolating the term of order \texorpdfstring{$Q$}{Q}}\label{sec:variance}

Fix $H$ and either conductor convention. In this section
let $\Phi$ be smooth of compact support or the indicator
of $(0,1]$ with $\wh\Phi(s)=1/s$, or $W$.
Write $M(Q)$ for the
chosen moment with this weight, $d=d_H^*(0)$ and
$F_H=F_{H,0}$ from \eqref{shcoeff}. We calculate the
contribution from cubes to two more orders and relate
the rest at scale $Q$ to a truncated mean square.

\subsection{The cube contribution in a product formula}
For the family prime to three define $b_q(k)$ by summing
$\chi(k)$ over the characters of conductor $q$ and put
$b_1(k)=1$ temporarily.
For $\real s>1$,
\begin{equation}\label{fk}
 \cF_k(s)=\sum_{q\ge1}\frac{b_q(k)}{q^s}
 =\prod_{\substack{p\equiv1\ (3)\\p\nmid k}}
 (1+c_p(k)p^{-s}),\qquad
 c_p(k)=\cub{k}{\fp}+\cub{k}{\bar\fp}\in\{2,-1\}.
\end{equation}
We use $c_p(k)$ only in the indicated range. The local density $c_p$
in \eqref{density} has no argument.
For $k\isc$ we have
\begin{align}
 \cF_k(s)&=\cF_1(s)\prod_{\substack{p\mid k\\p\equiv1\ (3)}}
 (1+2p^{-s})^{-1},\notag\\
 \cF_1(s)&=\zeta_K^{(3)}(s)
 \prod_{p\equiv1\ (3)} (1+2p^{-s})(1-p^{-s})^2
 \prod_{p\equiv2\ (3)} (1-p^{-2s}).\label{fk1}
\end{align}
The residue at $1$ is $\rho\prod_{p\mid k}c_p$, since
$\Res_{s=1}\zeta_K(s)=\pi/(3\sqrt3)$. The infinite products multiplying
$\zeta_K^{(3)}$ converge absolutely for $\real s>1/2$.
For $k\isc$ and $X\ge1$ we have, omitting the unit,
\begin{equation}\label{orth}
 \sum_{1<q\le X} b_q(k)=\rho X c(k)+O_\ep(X^{1/2+\ep} k^\ep).
\end{equation}
Indeed the counting function for $\zeta_K^{(3)}$ is
$2\pi X/(9\sqrt3)+O(\sqrt X)$ by counting lattice points in
a disc, dividing by the six units and removing the ideal above
three. Convolve with the other factors of \eqref{fk1}, whose
absolute Dirichlet series at $1/2+\ep$ is $O_\ep(k^\ep)$.
This bounds both the accumulated error and the tail in the
density. Removing $q=1$ costs $O(1)$.
From now on let $b_q^*(k)$ denote the character sum
in the chosen family with $b_1^*(k)=0$. For $k\isc$
the formula \eqref{orth} holds with $b_q^*,c^*$ in place
of $b_q,c$ by adding the conductors divisible by nine.

Set $\gfac(u)=\Gamma(1/4+u/2)^2/\Gamma(1/4)^2$.
The common root number in the completed product is
$\epsilon(\chi)\epsilon(\bar\chi)=1$. Define
\begin{equation}\label{V}
 V(y)=\avint{2} e^{u^2}\gfac(u)y^{-u}\frac{\dd u}{u}.
\end{equation}
Moving the line from $2$ to $-2$ for the completed product and then
using its evenness gives exactly
\begin{equation}\label{afe}
 M(Q)=2\sum_{m,n\ge1}\frac1{\sqrt{mn}}\!
 \sum_{q>1} b_q^*(Hmn^2)\Phi(q/Q)V(\pi mn/q).
\end{equation}
In this contour argument the completed functions are entire. At zero
$V(y)=1+O(y^{1/4})$, and at infinity $V$ decays faster than any
negative power. The corresponding derivative estimates hold under
$y\,\mathrm d/\mathrm dy$ by shifting the line in \eqref{V}.
Write $\operatorname{Diag}_H$ for the part of \eqref{afe}
with $Hmn^2\isc$, including all such pairs with $m\ne n$.
In this subsection write $\cA_H^*(w)$ for $\cA_H^*(w,w)$.

\begin{proposition}\label{prop:diag}
For either family we have
\begin{align}
 \operatorname{Diag}_H={}&Q\big(F_H(0)\cL+F'_H(0)\big)
  + Q^{5/6}\big(J_H(0)\cL+J_H'(0)\big)
  +O_{H,\Phi,\ep}(Q^{2/3+\ep}),                         \label{cubeasym}
\end{align}
where, with $u=v-1/6$,
\begin{equation}\label{JH}
 J_H(v)=\frac{2\rho v^2}{u}\, e^{u^2}\gfac(u)\pi^{-u}
 \wh\Phi(1+u)\zeta(1+2u)\cA_H^*(1/2+u).
\end{equation}
The function $J_H$ is regular at zero, with $J_H(0)>0$
for nonnegative nonzero $\Phi$.
\end{proposition}
\begin{proof}
Writing $m=ga,n=gb$, $(a,b)=1$, gives
\begin{equation}\label{cubecount}
 \sum_{\substack{Y\le mn\le 2Y\\ Hmn^2\isc}}\frac1{\sqrt{mn}}\ll1
\end{equation}
by \eqref{logab}, since the sum of $1/g$ in a fixed ratio
interval is bounded. Apply partial summation with \eqref{orth}
against $\Phi(x/Q)V(\pi mn/x)$, including the possible jump at
$Q$. The estimates on $V$ and \eqref{cubecount} give total
error $O_{H,\Phi,\ep}(Q^{1/2+\ep})$. Use the counting error
with a smaller $\ep$ to allow for summation in $mn$.
For $0<x<1$ the counting error is $O(x)$, and for
$mn\gg Q$ the weight has rapid decay in $mn/Q$.

Write
\begin{align}
 \sum_{Hmn^2\isc}\frac{c^*(Hmn)}{(mn)^w}
  &=\zeta(2w)\cA_H^*(w)
   =\zeta(2w)\frac{\zeta(3w)^2}{\zeta(6w)}\,\mathcal R_H^*(w).
                                                         \label{Dseries}
\end{align}
Here $\mathcal R_H^*(w)=\prod_p D_{H,p}(p^{-w})/U_0(p^{-w})$
in the first family. For unrestricted conductors multiply by
$1+2\one_{3\nmid H}/(9U_0(3^{-w}))$. These identities follow
from \eqref{local}. For $p\nmid 3H$ the local factor of
$\mathcal R_H^*$ is $1+O_\delta(p^{-1-2\real w})$
on $\real w\ge\delta>0$. Hence this function is holomorphic
and bounded there.

The main expression from partial summation is
\begin{equation}\label{cubeintegral}
 2\rho Q\avint{2} e^{u^2}\gfac(u)(Q/\pi)^u\wh\Phi(1+u)
 \zeta(1+2u)\cA_H^*(1/2+u)\frac{\dd u}{u}.
\end{equation}
Move the line to $\real u=-1/3+\ep$, so that the reciprocal of
$\zeta(6w)$ in \eqref{Dseries} is bounded absolutely. At $u=0$ the
integrand including the prefactor is $Qe^{u^2}Q^u F_H(u)/u^2$.
At $u=-1/6$ it is $Q^{5/6} Q^v J_H(v)/v^2$. These are the only
poles crossed. The two residues give \eqref{cubeasym}. More explicitly,
\begin{equation}\label{Jpos}
 J_H(0)=-\frac{4\rho}{3}\,
 e^{1/36}\pi^{1/6}\gfac(-1/6)\wh\Phi(5/6)
 \frac{\zeta(2/3)}{\zeta(2)}\mathcal R_H^*(1/3).
\end{equation}
All factors following the minus sign are positive except
$\zeta(2/3)<0$ when $\Phi$ is nonnegative and nonzero.
\end{proof}

This $Q^{5/6}$ contribution depends on the chosen splitting.
For example, inserting $(1-36u^2)^2$ in \eqref{V} leaves the
product identity and the residue at zero unchanged and kills
the entire residue at $-1/6$. Consequently \eqref{cubeasym}
alone does not identify a term of this order for $M(Q)$.
In fact the two noncube sums differ by the opposite of the
change in \eqref{cubeasym}, since \eqref{afe} is exact
for both choices.

For clarity, the resulting unconditional estimate for the
noncubes in \eqref{afe} is
\[
 \left|2\sum_{Hmn^2\nsc}\frac{1}{\sqrt{mn}}
 \sum_{q>1} b_q^*(Hmn^2)\Phi(q/Q)V(\pi mn/q)\right|
              \ll_\Phi Q\min(\cL,J).
\]
To see uniformity, when $R\le Q$ reduce $H\le R^3$ as
in Section~\ref{sec:intro}. In the counting error of
\eqref{orth} allow $H^\ep\le Q^{3\ep}$ and take $\ep$
small. The local quotient $D_{H,p}/U_0$ at $p\mid H$
is either $c_p$ or $c_p x/(1-x+x^2)$, $x=p^{-w}$.
On $\real w\ge1/6$ the latter has modulus at most one
for all sufficiently large primes, while each of the
remaining finitely many factors is bounded. Thus
$\mathcal R_H^*$ and the needed derivatives near the
two poles are uniformly bounded by the same arguments
and Cauchy's formula. Apply Theorem~\ref{thm:main}.
For $R>Q$ it suffices to bound the whole moment by
the untwisted one with absolute weights, and the cubes
by $O_\Phi(Q\cL)$ using \eqref{cubecount} and the
character count.

\subsection{The centered square}
Choose the single factor $G_0(v)=1-4v^2$ in \eqref{fshift}
and put
\begin{align}
 N_q&=\sqrt q\,e^{-D},\qquad S_\chi=P_{N_q}(\chi;f_0),
               \qquad T_\chi=S_\chi+\epsilon_\chi\cl{S_\chi},\notag\\
 \mathcal R_H^\Phi(Q,D)
   &=\sum_\chi^*\chi(H)\Phi(q/Q)|L(1/2,\chi)-T_\chi|^2.
 \label{varres}
\end{align}
The integral below uses only the known height-dependent leading
coefficients, defined by the Euler products themselves for all
real $t$. Define
\begin{align}
 V_H^*
  =\frac2\pi\int_0^\infty
   \frac{e^{-2t^2}(1+4t^2)^2 |C(\ii t)|^2
                  \real d_H^*(t)-d}{t^2}\dd t .
 \label{varconst}
\end{align}
It converges absolutely by evenness and smoothness of the real
part near zero and boundedness of the Euler products at infinity.

\begin{proposition}\label{prop:variance}
There is an absolute $c>0$ such that for $1\le D\le\cL/20$,
\begin{align}
 M(Q)-Q\big(d\wh\Phi(1)\cL+F_H'(0)\big)
   ={}&\mathcal R_H^\Phi(Q,D)
       -Q(2Dd+V_H^*)\wh\Phi(1)\notag\\
      &{}+O_{H,\Phi}\big(Qe^{-c\sqrt D}\big).             \label{varformula}
\end{align}
One may replace the left side by $M(Q)-\operatorname{Diag}_H$.
If $D,D+h$ both lie in this range, then
\begin{align}
 \mathcal R_H^\Phi(Q,D+h)-\mathcal R_H^\Phi(Q,D)
   =2h d\wh\Phi(1) Q
           +O_{H,\Phi}\big(Qe^{-c\sqrt{\min(D,D+h)}}\big). \label{varincrement}
\end{align}
For $\Phi=W$ replace $e^{-c\sqrt x}$ by $e^{-cx}$
in both bounds.
\end{proposition}

\begin{proof}
We first use $W$ or a test supported on $[1/2,2]$,
smooth or an interval. By \eqref{u24} at $z=0$, the difference
$L(1/2,\chi)-T_\chi$ is the sum of the two integrals
in \eqref{single} over $[0,D]$. In the difference
$M(Q)-\mathcal R_H^\Phi(Q,D)$ only the complement of
the square $[0,D]^2$ remains. Apply \eqref{kernelsharp24}
there, or \eqref{E23} for $W$, for $D$ sufficiently
large in terms of $H$, after removing the negligible
tails as before. Integration preserves the respective
decay on reducing the exponent constant.
Bounded $D$ can be included by \eqref{E23} at zero
frequency and $H=1$, Cauchy--Schwarz and \eqref{cube24}
on a bounded square. Thus to within the claimed error
only the two cube integrals remain.

Put $\rho_*=\rho$ in the family prime to three,
$\rho_*=11\rho/9$ otherwise, and let $c_{p,*}=c_p$
except that $c_{3,*}=9/11$ in the latter family.
Write $c_\star(n)=\prod_{p\mid n}c_{p,*}$, so that
$\rho_* c_\star(n)=\rho c^*(n)$. For $q=Qy$ put
$M=\sqrt q$ and $N=N_q$. The two cube integrals add to
\begin{align}
 2\rho_* Q\int_0^\infty\Phi(y)
  \sum_{Hmn^2\isc}\frac{c_\star(Hmn)}{\sqrt{mn}}\big[
  & f_0(m/M)f_0(n/N)+f_0(m/N)f_0(n/M)\notag\\
  &{}-f_0(m/N)f_0(n/N)\big]\dd y .                     \label{varthree}
\end{align}
The two mixed products are kept separately for a general twist.
Write $m=ga$, $n=gb$, and let $\sum_{a,b}'$ mean
$(a,b)=1$, $Hab^2\isc$. We may replace both weights
at length $M$ by one in \eqref{varthree}. Indeed
$|1-f_0(v)|\ll v^\eta$ for $\eta=1/16$ and
$\sum_{g\ge1}g^{\eta-1}|f_0(gb/N)|\ll(N/b)^\eta$.
The change costs $O(Qe^{-\eta D})$ by \eqref{logab}.

Put
\[
 B_{ab}(s)=c_\star(Hab)\prod_{p\nmid Hab}
                     \big(1+(c_{p,*}-1)p^{-s}\big).
\]
Then $\sum_g c_\star(Habg)g^{-s}=\zeta(s)B_{ab}(s)$.
The product for $B_{ab}$ is absolutely convergent and uniformly
bounded on $\real s\ge1/2$. For $w_1,w_2$ close to $1/2$ we have
by \eqref{twodiag}
\begin{equation}\label{vargcd}
 \rho\cA_H^*(w_1,w_2)
 =\rho_*\sum_{a,b}'\frac{B_{ab}(w_1+w_2)}{a^{w_1}b^{w_2}}.
\end{equation}
This follows first by grouping the terms by $g$ and then by
\eqref{logab}. It remains valid on $\real w_1=\real w_2=1/2$.

Write $f(v)=f_0(e^v)$ in the rest of this proof and define
\[
 c_f=\int_\R(f(v)-\one_{v\le0})\dd v=C'(0),\qquad
 c_f(r)=\int_\R\big(f(v+r/2)f(v-r/2)-\one_{v\le0}\big)\dd v.
\]
The value of $c_f$ follows by subtracting $1/u$ from the
Mellin transform in \eqref{single} and taking $u=0$.
For $r=\log(a/b)$, the $g$-sum with harmonic weight and with
the bracket after the above replacements equals
\begin{align}
 &B_{ab}(1)\big(\log N+\gamma+2c_f
                      -\tfrac12\log(ab)-c_f(r)\big)
 + B_{ab}'(1)
 +O\!\left(((a+b)/N)^\eta\right).
 \label{varharm}
\end{align}
To see this let $h(v)=f(v+\log a)+f(v+\log b)
-f(v+\log a)f(v+\log b)$. The constant term of its bilateral
Laplace transform at zero is
$2c_f-\frac12\log(ab)-c_f(r)$ by translation. On the line
$\real z=-\eta$ the continued transform is bounded by
$C((a+b)^\eta)(1+|\imag z|)^{-4}$.
Indeed write it as the transform of $-h'$ divided by $z$,
differentiate the product and integrate by parts. The derivatives
of $f$ of positive order have exponential decay at the negative
end and arbitrary exponential decay at the positive end.
Each translated derivative costs at most $a^\eta$ or $b^\eta$
in this norm, while the other factors are bounded. Move the
Mellin line in the integral with the further factors
$N^z\zeta(1+z)B_{ab}(1+z)$ to $-\eta$. Its residue at zero and
new integral give \eqref{varharm}. The error sums absolutely
by \eqref{logab}.

For the remaining constant use the real signed density
$w(v)=-f'(v)$, with integral one and first moment $c_f$.
Its characteristic function is
$e^{-t^2}(1+4t^2)C(\ii t)$ by integration by parts and
continuation. Integrating first in the variable $v$ in $c_f(r)$
and writing the minimum of two real numbers via their absolute
difference gives
\begin{align*}
 2(c_f(r)-c_f)
 &=-\iint_{\R^2}|y-z-r|\,w(y)w(z)\dd y\dd z\\
 &=\frac{2}{\pi}\int_0^\infty
   \frac{e^{-2t^2}(1+4t^2)^2|C(\ii t)|^2\cos(rt)-1}{t^2}\dd t .
\end{align*}
The second equality uses the cosine integral for the absolute
value. All interchanges follow from the finite absolute first
moment of $w$ and \eqref{logab}. In particular by \eqref{vargcd}
the sum of these expressions with weights
$\rho_* B_{ab}(1)/\sqrt{ab}$ is $V_H^*$.

Insert \eqref{varharm} in \eqref{varthree}.
Differentiation of \eqref{vargcd} on the diagonal gives
the terms $2B_{ab}'(1)-\log(ab)B_{ab}(1)$. Using
$2\log N=\cL+\log y-2D$ gives
\begin{align}
 M(Q)-\mathcal R_H^\Phi(Q,D)
    ={}& Q\wh\Phi(1)\big[d\cL-2Dd+C_H^*-V_H^*\big]
            +Q d\wh\Phi'(1)\notag\\
     &{}+O_{H,\Phi}\big(Qe^{-c\sqrt D}\big),\label{varindep}\\
 C_H^*&=(2\gamma+2C'(0))d+
     \rho\left.\frac{\dd}{\dd z}
          \cA_H^*(1/2+z,1/2+z)\right|_{z=0}.
 \notag
\end{align}
Since $F_H'(0)=C_H^*\wh\Phi(1)+d\wh\Phi'(1)$,
this is \eqref{varformula}, with the stronger error
for $W$ since all its fixed Mellin moments are finite.
These estimates allow
$D\le\cL/10$, since the power error from \eqref{varharm}
still decays exponentially in $D$.

For the sharp sum apply the formula to $X/2<q\le X$
with $X=2^{-j}Q\ge Qe^{-D}$. We keep $D$ unchanged as
the length $N_q$ moves with $q$, and $D\le(\log X)/10$.
For the remaining intervals the difference of the moment
and the leading logarithmic term is $O_H(X)$ by
Theorem~\ref{thm:main}. On each such interval the square
in \eqref{varres} costs $O(XD^2)$ by Cauchy--Schwarz
in the integral on $[0,D]$, using \eqref{height23} with
\eqref{ent24} and \eqref{dec22} for all lengths, including
the individual bound for conductor nine. The omitted range
therefore costs $O_H(Qe^{-D}(1+D)^2)$ after the leading
logarithmic terms are subtracted on each scale. As in the
proof of Theorem~\ref{thm:shift}, the continuous main terms
add to the ones for the sharp cutoff. The same argument, or
a finite dyadic division, treats compact smooth weights.
This proves \eqref{varformula}, and \eqref{cubeasym} allows
the indicated replacement. Subtraction gives \eqref{varincrement}.
\end{proof}

For example, with $H=1$ and conductors prime to three,
numerical integration of \eqref{varconst} gives
$V_1\simeq-7.441956$. For the sharp cutoff halving $N_q$
increases the square by
$(2d_1\log 2+o(1))Q=(1.8746528\ldots+o(1))Q$ as $D\to\infty$
in the range of the proposition. Determining the coefficient
of $Q$ for $M(Q)$ still requires the value of the centered
square at one length, up to $o(Q)$.

\section{Local restrictions and a mollified second moment}\label{sec:app}

The twist in \eqref{sharp} allows one to impose finitely
many conditions on the values of the characters and also
to include a short mollifier. We use the notation
$\rho_*,c_{p,*}$ introduced in the proof of
Proposition~\ref{prop:variance}. By \eqref{orth} the
number of characters up to $Q$ is
$\rho_* Q+O_\ep(Q^{1/2+\ep})$.

\subsection{Local conditions in the square mean}
For a prime $p$ let $x=p^{-1/2}$ and let $Z_p$ take the value
zero with probability $1-c_{p,*}$ and each of $1,\omega,\omega^2$
with probability $c_{p,*}/3$. Denote expectation by $\E_0$.
Use independent variables at different primes. Put
\[
 A_p^{(1)}=\E_0\frac{1}{1-xZ_p},\qquad
 A_p^{(2)}=\E_0\frac{1}{|1-xZ_p|^2}.
\]
They equal $1+c_{p,*}x^3/(1-x^3)$ and
$1+c_{p,*}(U_0(x)-1)$, respectively. Use a new independent
probability law $\E_2$ with local density
$|1-xZ_p|^{-2}/A_p^{(2)}$ relative to this law. For a positive
integer $n$ put $Z(n)=\prod_{p^a\parallel n}Z_p^a$. Then
\begin{align}
 d_1^*&=\rho_*\prod_p(1-p^{-1}) A_p^{(2)},&
 \frac{d_H^*}{d_1^*}&=\E_2 Z(H).
 \label{probmodel}
\end{align}
These follow by expanding the local geometric series and
using \eqref{dH}. At $3$ in the full family note that
$(11/9)A_3^{(2)}=U_0(3^{-1/2})+2/9$.
For $p\mid H$ the zero value of $Z_p$ contributes nothing.

In particular let
\[
 r_p=\E_2|Z_p|^2=\frac{c_{p,*}U_0(x)}{A_p^{(2)}},\qquad
 m_p=\E_2 Z_p=r_p\frac{x}{1-x+x^2}.
\]
The local probabilities under the second law are
\begin{equation}\label{probs}
 \Prb_2(0)=1-r_p,\qquad
 \Prb_2(1)=\frac{r_p+2m_p}{3},\qquad
 \Prb_2(\omega)=\Prb_2(\omega^2)=\frac{r_p-m_p}{3}.
\end{equation}
For example, even at the inert prime $2$, where $\chi(2)$
cannot vanish, the three possible nonzero values have unequal
weights in the limiting square mean.

\begin{corollary}\label{cor:local}
Given a finite set of primes $\mathcal P$ and prescribed values
$z_p\in\{0,1,\omega,\omega^2\}$ for $p\in\mathcal P$, put
$U=\prod_{p\in\mathcal P}p$ and $j=\#\{p:z_p=0\}$. Then
\begin{align*}
 \sum_{q\le Q}\sum_{\substack{\chi\ {\rm in\ the\ family}\\
                 \chi(p)=z_p\ (p\in\mathcal P)}}
    |L(1/2,\chi)|^2
 ={}&d_1^* Q\cL \prod_{p\in\mathcal P}\Prb_2(z_p)\\
 &{}+O\big(2^j Q(1+\log U)\big).
\end{align*}
Here the inner characters have conductor $q$. In particular for
finitely many fixed primes the limiting values are independent
under this weighting.
\end{corollary}
\begin{proof}
For $z\ne0$ its indicator on the four values of $w=\chi(p)$ is
$(w^3+\bar z w+z w^2)/3$, and the zero indicator is $1-w^3$.
Expand the product and apply \eqref{sharp}, its extension to
all conductors when appropriate, and \eqref{probmodel}. The
absolute sum of the coefficients is at most $2^j$.
\end{proof}

\subsection{Extracting a first moment}
Put
\[
 k_*=\rho_*\prod_p A_p^{(1)},\qquad
 s_p=\frac{\E_0[Z_p/(1-xZ_p)]}{A_p^{(1)}}
     =\frac{c_{p,*}x^2}{1-(1-c_{p,*})x^3},
 \qquad x=p^{-1/2}.
\]
The product for $k_*$ is absolutely convergent.
The following consequence of \eqref{E23} will suffice for
the mollifier. There are absolute constants $\delta,c>0$
such that for $\rad H\le Q^\delta$ we have
\begin{align}
 \sum_{q\le Q}\sum_\chi^*\chi(H)L(1/2,\chi)
    &= Q k_H+O(Q e^{-c\sqrt{\cL}}),&
 k_H&=\rho\sum_{Hm\isc}\frac{c^*(Hm)}{\sqrt m}.
                                                        \label{firstapp}
\end{align}
For squarefree $H$ the condition says $m=H^2 n^3$, so
$k_H=k_*\prod_{p\mid H}s_p$. In general
$\sum_{Hm\isc}m^{-1/2+\eta}\ll_\eta1$ uniformly for
$0\le\eta<1/6$, since $m$ is a fixed cubefree integer
times a cube.

We prove \eqref{firstapp} on $Q/2<q\le Q$ with factor $1/2$
in the main term. To realize the constant one as the
second polynomial in the correlations, put
\[
   k_0(e^w)=(w-1)e^{-w^2/4},\qquad
   k_1(e^w)=(w^2-3)e^{-w^2/4}.
\]
Both satisfy \eqref{hclass}, since the Gaussian tilted
by $e^{w/2}$ has mean one and variance two. Set
$K_0=\beta\sqrt{\cL}$ for a small fixed $\beta>0$,
$D'=\cL/2+K_0$, $v=\log(q/Q)$, $r=K_0-v/2$ and
\[
 P^*(\bar\chi;v)=\tfrac12 e^{r^2/4}
 \big((r+1)P_{D'}^\circ(\bar\chi;k_0)
                        -P_{D'}^\circ(\bar\chi;k_1)\big).
\]
The coefficient of $1$ is one. At $n\ge2$, with
$w=\log n$, the coefficient apart from $\bar\chi(n)/\sqrt n$
is exactly
\[
            \big(1+(1-r)w/2-w^2/2\big)e^{-w^2/4-rw/2}.
\]
The sum of the absolute coefficients of the tail, including
$1/\sqrt n$, is $O(e^{-cK_0+v^2/2})$. For $|v|\le K_0$
use $r\ge K_0/2$ and $w\ge\log2$. Outside that interval
sum on unit intervals in $w$ and complete the square,
at cost $O((1+|v|)^C e^{v^2/16+C|v|})$.

Use the approximant of Section~\ref{sec:sharp} to
$f=\one_{(1/2,1]}$, replacing the outer Gaussian in
$\phi_T$ and its reciprocal inside the convolution by
$W^2$ and its reciprocal. Denote the result by $\phi^+_T$
and take $T=\exp(\beta\sqrt{\cL})$. Then
$|\phi_T^+|\ll W^2$ and \eqref{appro22} holds with
$\phi_T^+$ and the same $H_T$. Partial summation by
\eqref{orth} at $k=1$ gives
\[
   \sum_\chi^* H_T(q/Q)\ll Q/T+Q^{2/3}.
\]
Indeed the variation of the translated endpoint terms
is uniformly bounded since $H_0$ is decreasing on $[0,\infty)$,
and the Gaussian gives the same bound for the integral
of the variation against $y^{2/3}$. Use Cauchy--Schwarz
and the untwisted \eqref{smooth} for $W$. Replacing $f$
by $\phi_T^+$ and inserting $P^*(\bar\chi;v)$ in
the first moment therefore costs $O(Qe^{-c'\sqrt{\cL}})$.

We may now apply \eqref{single} at zero and \eqref{E23}.
In detail, the tests for the two resulting polynomials
of parameter $D'$ are $\phi_T^+$ times $e^{r^2/4}/2$,
with the extra factors $r+1$ and $-1$, respectively.
After dividing by $W$ their Fourier measures in $v$ are
convolutions of the measure supported on $[-8T,8T]$ of
variation $O(1+\log T)$ and densities bounded by
$C e^{C K_0^2-c\tau^2}$. This follows by the Gaussian
transform of $e^{-v^2+(K_0-v/2)^2/4}$ times a linear
polynomial. In \eqref{E23}, integrate over the Fourier
measures and over $0\le D\le\cL$. The total error is
\[
 \ll Q R^C\exp\big(C K_0^2+C\log^2(2+T)-c\cL\big)
\]
since $D'\ge\cL/2$. Choose $\beta,\delta$ sufficiently
small to save a power of $Q$. The discarded tails in
\eqref{u24} remain negligible.

In the remaining cube integral we can again discard
$n\ge2$ at cost $O(Qe^{-cK_0})$, by the absolute
coefficient bound and the uniform cube sum in $m$ with
$Hn^2$ in place of $H$. At $n=1$ the result is
\[
 \rho Q\int_0^\infty \phi_T^+(y)
       \sum_{Hm\isc}\frac{c^*(Hm)}{\sqrt m}
                     f_0(m/\sqrt{Qy})\dd y .
\]
Replacing $f_0$ by one saves a fixed power in the error
by $|1-f_0(x)|\ll x^{1/16}$ and the same cube bound.
Replacing $\phi_T^+$ by $f$ costs $O(Q/T)$.
This gives the assertion on the interval. Sum over
dyadic scales down to $\sqrt Q$, halving $\delta$ if
necessary. The initial segment costs $O(\sqrt{Q\cL})$
by Cauchy--Schwarz and the sharp second moment.
This proves \eqref{firstapp}.

\subsection{A mollified moment and nonvanishing}
The next application uses only a logarithmic length. It is
convenient to specify the polynomial in an orthogonal basis.
Let $v_p=r_p-m_p^2>0$. For squarefree $d$ put
\[
 Y_d(\chi)=\prod_{p\mid d}(\chi(p)-m_p),\quad
 \beta_d=\prod_{p\mid d}\frac{s_p-m_p}{v_p},\quad
 G(M)=\sum_{d\le M}\mu^2(d)\prod_{p\mid d}\frac{(s_p-m_p)^2}{v_p}.
\]
Define $\mathcal P_M(\chi)=\sum_{d\le M}\mu^2(d)\beta_d Y_d(\chi)$.
Use the same notation at $Z_p$ in place of $\chi(p)$.
\begin{corollary}\label{cor:nonvanish}
For $2\le M\le\log Q$ the two sharp sums satisfy
\begin{align}
 \sum_{q\le Q}\sum_\chi^* L(1/2,\chi)\mathcal P_M(\chi)
       &= k_*QG(M)+O(Qe^{-c\sqrt{\cL}}),\notag\\
 \sum_{q\le Q}\sum_\chi^* |L(1/2,\chi)\mathcal P_M(\chi)|^2
       &=d_1^*Q\cL G(M)+O(Q M\log(2M)),\label{mollified}\\
 G(M)&=\frac{\rho_* d_1^*}{k_*^2}\log M+O(1).\notag
\end{align}
In particular the number of nonzero central values in either
family of conductors at most $Q$ is at least
\begin{equation}\label{nonvan}
 \frac{\rho_* Q}{\log Q}
        \big(\log\log Q-\log\log\log Q-O(1)\big).
\end{equation}
\end{corollary}
\begin{proof}
For a single prime the weight of the first moment is
$(1-x\bar Z_p)$ times the weight of the square mean before
normalization. Consequently
\[
 1-xm_p=A_p^{(1)}/A_p^{(2)},\qquad
 s_p-m_p=\frac{-x v_p}{1-xm_p}.
\]
The variables $Y_d(Z)$ are orthogonal in $\E_2$, by independence
and the zero means of their factors. Their squared norms are
$\prod_{p\mid d}v_p$. Thus $\E_2|\mathcal P_M(Z)|^2=G(M)$.
Expanding $Y_d(\chi)$ in \eqref{firstapp} gives normalized
main term $\prod_{p\mid d}(s_p-m_p)$, which yields $G(M)$
again after multiplication by $\beta_d$ and summation.

For the errors, the absolute sum of the coefficients when the
polynomial is expanded in $\chi(h)$ is at most
\[
 \sum_{d\le M}\frac{\mu^2(d)}{\sqrt d}
              \prod_{p\mid d}\frac{1+m_p}{1-xm_p}
        \ll\sqrt M .
\]
Indeed each local ratio is $1+O(p^{-1/2})$. On expanding a
majorant $\prod_{p\mid d}(1+C/\sqrt p)$ and summing over
multiples, the resulting cost apart from $\sqrt M$ is at most
$\prod_p(1+C p^{-3/2})$. For the first error apply
\eqref{firstapp} with a smaller $c$. For the second error use \eqref{sharp} and \eqref{probmodel} on each
pair of monomials with $R\le M^2$.

Finally, put $\alpha_p=(s_p-m_p)^2/v_p$. The local relations give
\begin{align*}
 1+\alpha_p
 &=\frac{1-2x m_p+x^2 r_p}{(1-xm_p)^2}
     =\frac{A_p^{(2)}}{(A_p^{(1)})^2},\qquad
 \alpha_p=p^{-1}+O(p^{-3/2}).
\end{align*}
The Dirichlet series of $G$'s summands is therefore
$\zeta(1+s)\prod_p(1+\alpha_p p^{-s})(1-p^{-1-s})$.
The product converges absolutely on $\real s\ge-1/4$, and
its value at zero is $\rho_*d_1^*/k_*^2$. Convolution with
$1/n$ and the harmonic sum estimate prove the formula for $G(M)$.
Take $M=\lfloor\cL/\log\cL\rfloor$ in \eqref{mollified} and apply
Cauchy--Schwarz on the nonvanishing set. The relative cost
in the denominator is $O(1/G(M))$, and
$\log M=\log\log Q-\log\log\log Q+O(1)$.
This proves \eqref{nonvan}.
\end{proof}

\section*{Numerical check of the splitting}

For $\Phi=\one_{(0,1]}$, $H=1$ and conductors prime to
three, the four coefficients in \eqref{cubeasym}, in order,
are approximately
\[
    1.352276156,\qquad -17.31087646,\qquad
    1.458510672,\qquad 18.12966674.
\]
The large coefficients of the lower orders make the
convergence of the leading approximation quite slow.
The table compares the full sum $M$, the direct cube sum
$D$ from \eqref{afe}, and the four-term expression $D_4$.
All entries are divided by $Q$.
\[
\begin{array}{r|rrr|r}
 Q & M/Q & D/Q & D_4/Q &(M-D)/Q\\\hline
 10^4 &1.668463&1.945349&1.944099&-0.276885\\
 10^5 &3.050050&3.378595&3.383537&-0.328545\\
 10^6 &4.834285&5.198398&5.199483&-0.364113\\
 10^7 &6.975386&7.321596&7.322009&-0.346210\\
 10^8 &9.367519&9.687290&9.687520&-0.319771
\end{array}
\]

The full sum enumerates both local characters at each
prime of a conductor, combining conjugate pairs.
Set $\Theta_\chi(t)=\sum_{n\ge1}\chi(n)e^{-\pi tn^2/q}$.
The root number is computed from
$\Theta_\chi(t)=\epsilon_\chi t^{-1/2}\cl{\Theta_\chi(1/t)}$
at $t=1$ or $1.32$, using the larger amplitude and testing
both identities. Splitting the theta integral at one gives
$L(1/2,\chi)=B_\chi+\epsilon_\chi\cl{B_\chi}$, where
\[
 B_\chi=\sum_{n\ge1}\frac{\chi(n)}{\sqrt n}
      \frac{\Gamma(1/4,\pi n^2/q)}{\Gamma(1/4)} .
\]
For the cube sum at fixed $q$ put $x_p=p^{-1/2-u}$.
When $(H,q)=1$, use the Mellin series
\[
 \prod_{p\nmid q}U_0(x_p)\prod_{p\mid R_*} U_1(x_p)/U_0(x_p).
\]
When $(H,q)>1$ both twisted sums at this conductor vanish.

The last row uses $25\,940\,746$ characters. The
accompanying code repeats the computation on a second
interpolation grid and a different contour for the
cube sum. These floating-point checks test normalizations.
The data do not settle whether the last column has
limit zero.

\end{document}